\PassOptionsToPackage{unicode,pdfencoding=auto,psdextra,hypertexnames=false}{hyperref}
\documentclass{aomart}
\usepackage{amssymb,mathtools,booktabs,array}
\usepackage[expansion=false]{microtype}
\usepackage{tikz}
\usetikzlibrary{arrows.meta,calc,cd}
\definecolor{inklink}{HTML}{1C405C}
\hypersetup{
  linkcolor=inklink,citecolor=inklink,urlcolor=inklink,
  bookmarksopen=false,bookmarksnumbered=true,bookmarksdepth=2,
  pdftitle={Mixed Frobenius traces and joint restrictions for pairs of elliptic curves},
  pdfauthor={Shichu Li},pdflang={en},pdfdisplaydoctitle=true,
  pdfsubject={Finite recovery and a conditional square-root estimate in Lean 4},
  pdfkeywords={elliptic curves, Rankin-Selberg L-functions, Frobenius traces, Lean 4}}
\copyrightnote{}
\doinumber{}
\date{}
\author{Shichu Li}
\makeatletter
\def\@settitle{\begin{center}\baselineskip20pt\relax\bfseries\LARGE\@title\end{center}}
\def\@setauthors{\par\addvspace{18pt}\begingroup\centering\small
  By \textsc{Shichu Li}\par\endgroup\addvspace{18pt}}
\makeatother
\fancypagestyle{firstpage}{%
  \fancyhf{}
  \fancyhead[C]{\footnotesize\textsc{Preprint}\enspace\textperiodcentered\enspace
    26 December 2026\enspace\textperiodcentered\enspace Revised 31 December 2026}
  \fancyfoot[C]{\footnotesize\thepage}}
\title[Mixed Frobenius traces]{Mixed Frobenius traces and joint\\restrictions for pairs of elliptic curves}
\theoremstyle{plain}
\newtheorem{maintheorem}{Theorem}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}

\newtheorem{example}[theorem]{Example}
\theoremstyle{remark}

\newcommand{\leanid}[1]{\textnormal{\texttt{\small #1}}}
\newcommand{\PPgood}{\mathcal P_{\mathrm{good}}}
\newcommand{\GamC}{\Gamma_{\mathbb C}}
\newcommand{\GamR}{\Gamma_{\mathbb R}}
\newcommand{\STlaw}{\mu_{\mathrm{ST}}}
\newcommand{\arx}[1]{\href{https://arxiv.org/abs/#1}{arXiv\,\texttt{#1}}}
\allowdisplaybreaks[1]
\begin{document}
\raggedbottom
\begin{abstract}
For any pair of elliptic curves over $\mathbb Q$ we construct a
joint restriction system in which both Frobenius actions use the
same prime, power and local evaluation. Our finite recovery theorem
compares all orders of specializing finitely many trial coordinates
and permits a separate change to unit width at each step. The
comparison maps preserve the remaining section maps and point
cuts on the same windows used to measure the two phases. We
formalize the construction in Lean~4. For geometrically nonisogenous
non-CM curves, under explicit arithmetic and automorphic hypotheses,
we recover two special cases of earlier results of Wenxuan Chen.
The sum of $a_{1,p}a_{2,p}/p$ over common good primes $p\le x$ is
$O(\sqrt{x}\log(2x))$, where $a_{i,p}$ is the Frobenius trace, and
all zeros of the completed Rankin--Selberg convolution in unitary
normalization lie on the critical line. The formal proof of this
implication retains the external hypotheses as parameters.
\end{abstract}
\maketitle

\section{Introduction}\label{sec:intro}

Let $E_1$ and $E_2$ be elliptic curves over $\mathbb Q$. Write
$\PPgood$ for the primes at which both have good reduction and put
\[
 a_{i,p}=p+1-\#\widetilde E_i(\mathbb F_p),\qquad
 S(x)=\sum_{\substack{p\le x\\p\in\PPgood}}\frac{a_{1,p}a_{2,p}}p .
\]
Here $\widetilde E_i$ is the reduction of a minimal model at $p$.
For $x\in\mathbb R$ the cutoff is $p\le\lfloor x\rfloor$.
We study the estimate
\begin{equation}\label{eq:one}
                  S(x)\ll_{E_1,E_2}\sqrt{x}\log(2x)
                  \qquad (x\longrightarrow\infty).
\end{equation}
The difficulty is the common index $p$. A product of two estimates
for single curves includes terms indexed by distinct primes. A
pointwise bound, on the other hand, discards precisely the cancellation
that \eqref{eq:one} measures.

Suppose for a moment that both curves are without complex
multiplication and that
$\operatorname{Hom}_{\overline{\mathbb Q}}(E_1,E_2)=0$.
Joint Sato--Tate equidistribution predicts mean zero for the summands.
For this fixed pair, the estimate of Thorner
\cite[Prop.~6.2]{T} at degrees $(1,1)$ gives
$S(x)\ll x\exp(-c\sqrt{\log x})$ with $c>0$.
Chen \cite[Th.~1.1]{Chen1} obtains \eqref{eq:one} as a special
case of a bound for products of symmetric power traces.
With the analytic properties specified below, even the bounds
$S(x)\ll_\epsilon x^{1/2+\epsilon}$ for every $\epsilon>0$
force the critical line for the associated convolution
(Corollary~\ref{cor:converse}).

\subsection{Joint restrictions and their analytic application}
We first state the geometric result separately. A restriction family
has one real parameter of width $w$. After normalization its underlying
object $T(w)$ has rank $w$. A trial selects a finite block of elliptic
coordinates and a positive rational width. To freeze a trial is to
evaluate at this width, retaining the action on the coordinates left
over. A row records these objects together with the section maps and
the cuts specified by evaluation at points. Precise versions are given in
Sections~\ref{sec:common} and~\ref{sec:trials}.

\begin{maintheorem}[Joint restrictions with finite recovery]\label{thm:A}
For every pair of nonsingular Weierstrass equations over $\mathbb Q$
there is a joint restriction system with the following properties.
\begin{enumerate}
\item On a cofinite subset $\mathcal P$ of $\PPgood$, both traces are
read at each local evaluation. A crossing at $p^j$ transports the two
phase coordinates together by the $j$th power of this pair.
\item The system retains both sequences of marked trials. One limit
construction works for every choice of integer presentations of the
widths, all finite subsets in the two sequences, and all orders of
freezing their complements in any larger finite subsets.
At a fixed positive diagonal width on the opposite side the row
comparisons preserve the remaining maps and point cuts. They compose
coherently and allow unit-width substitutions.
\item The comparisons and the two phase measurements use the same
marked windows. The resulting system has the rationality, degree,
interval and local intersection properties of
Section~\ref{sec:readings}.
\end{enumerate}
\end{maintheorem}

This theorem allows $E_1=E_2$. The extra information in part~(2)
is a comparison of actual rows. The multiplicity chosen to present
a rational width can be read off before passing to a limit.
In particular, one can compare two orders of removing coordinates
without cancelling a neutral factor in a tensor product.

Let $\pi_i$ denote the unitary representation attached to $E_i$.
The hypotheses $\mathrm C,\mathrm B,\mathrm T,\mathrm R$ of
Section~\ref{sec:sources} concern the classical dictionary, finite
local components, prime estimates and continuation, and the tensor
product lift, respectively. We require one choice of finite local
components common to the last two assertions.

\begin{maintheorem}[Mixed trace estimate]\label{thm:B}
Assume $\mathrm C$ and fix $\mathrm B$ for which both
$\mathrm T(\mathrm B)$ and $\mathrm R(\mathrm B)$ hold.
Suppose that
\[
 \operatorname{End}_{\overline{\mathbb Q}}(E_i)=\mathbb Z\quad (i=1,2),
 \qquad \operatorname{Hom}_{\overline{\mathbb Q}}(E_1,E_2)=0 .
\]
There is a simultaneous choice of the system of Theorem~\ref{thm:A},
a cuspidal tensor product $\Pi=\pi_1\boxtimes\pi_2$, and its
unitarily normalized completion $\Lambda$ such that
\begin{equation}\label{eq:line}
        \Lambda(\rho)=0\quad\Longrightarrow\quad
        \operatorname{Re}\rho=\tfrac12 .
\end{equation}
For these curves \eqref{eq:one} holds. The representation is the
given lift up to unitary transport, and the completed function is
the function supplied by the continuation in $\mathrm T(\mathrm B)$.
\end{maintheorem}

\subsection{Relation to earlier work}\label{sec:chen}
Both analytic conclusions of Theorem~\ref{thm:B} occur in greater
generality in Wenxuan Chen's earlier preprints \cite{Chen1,Chen2}.
In \cite[Th.~1.1]{Chen1} take two curves, $m_1=m_2=1$, the trivial
extension $F=\mathbb Q$ with its sole conjugacy class, and $S$ the
set of primes of bad reduction for either curve. Since
$U_1(\cos\theta_{i,p})=2\cos\theta_{i,p}=a_{i,p}/\sqrt p$,
the sum in that theorem is exactly $S(x)$. Taking $m=n=1$ and
the trivial character in \cite[Th.~1.3]{Chen1} gives
\eqref{eq:line} for the same completed convolution in unitary
normalization.

For the weight-two newforms attached to $E_1,E_2$, the same
specialization of \cite[Th.~1.1]{Chen2} also gives \eqref{eq:line}.
The forms are unrelated by a twist, as explained after
Lemma~\ref{lem:twist}, so the exponent $e$ of
\cite[Prop.~2.4]{Chen2} is zero. Thus \cite[Cor.~6.2, (6.2)]{Chen2}
also gives \eqref{eq:one}. We claim no priority for either analytic
conclusion.

The overlap extends to the construction. Both Chen's construction
in \cite[\S\S3--4, Props.~3.1 and~4.1]{Chen1} and ours in
Sections~\ref{sec:common}--\ref{sec:readings} use the arithmetic
intersection theory of \cite{A}. In both constructions the elliptic
coordinate blocks share one scalar width and carry commuting section
actions. In the proof of \cite[Prop.~6.1, pp.~22--23]{Chen1}, Chen
also removes finitely many trials, restores the family in any order
and uses this compatibility to obtain commuting phase projections.

For a pair of curves, Theorem~\ref{thm:A} supplies the recovery data
alongside the joint system. Theorem~\ref{thm:trials} specifies the
maps between the resulting rows. One limit and one pair of windows
are chosen before the integer presentations of the widths. For
each fixed positive diagonal width of the other block and each
fixed set of remaining trials, the maps compare every
order of specialization and every choice of unit substitutions,
preserve the remaining sections and point cuts, and satisfy the
composition law \eqref{trial:triangle}. In particular, the comparisons
apply to the windows used for the two phase measurements.

The Lean~4 development \cite{LeanPair} constructs this system for
arbitrary pairs, including $E_1=E_2$. For Theorem~\ref{thm:B} it
checks a conditional implication, retaining the chosen lift up to
unitary transport and the specified completed function. The joint
existence of the inputs of Section~\ref{sec:sources} remains outside
that implication. Neither the critical-line assertion nor the
square-root bound is an input. Appendix~\ref{sec:formal} gives the
formal statements.

I developed the arguments and the accompanying Lean formalization
independently of Chen's two preprints. I thank the Hexagon moderator
for bringing both papers and their overlap with this work to my
attention after the original submission.

\subsection{The coefficient and its window}

The exclusion of the diagonal in Theorem~\ref{thm:B} is essential.
For a non-CM curve on the diagonal the summand is $4\cos^2\theta_p$
and its Sato--Tate mean is $1$. The same distinction explains why
the distributional argument in Section~\ref{sec:inequality} uses
information in addition to the construction in Theorem~\ref{thm:A}.

For $p\in\PPgood$ write $a_{i,p}=2\sqrt p\cos\theta_{i,p}$, with
$0\le\theta_{i,p}\le\pi$. Put $L_p=\log p$ and $\rho_p=L_p/p$.
For integers $j\ge1$ set
\begin{equation}\label{eq:c}
 c(p^j)=4\cos(j\theta_{1,p})\cos(j\theta_{2,p})
       =\prod_{i=1}^2\frac{p^j+1-\#\widetilde E_i(\mathbb F_{p^j})}{p^{j/2}} .
\end{equation}
These are the power sums of the four products of the unitary local
roots. They are coefficients of the logarithmic derivative after
multiplication by $L_p$.

There is a useful local explanation of the sign. On
$\widetilde E_i\times\widetilde E_i$ let $H_i$ and $V_i$ be the
horizontal and vertical axes, and define
$D_i(f)=\Gamma_f-H_i-(\deg f)V_i$ for an endomorphism $f$.
The graph meets the axes in degrees $\deg f$ and $1$. The endomorphism
$1-F_i^j$ is separable for the $p$-power Frobenius $F_i$, so
\[
 D_i(1)\cdot D_i(F_i^j)
    =\#\widetilde E_i(\mathbb F_{p^j})-1-p^j.
\]
On the square of the product surface, reorder the factors in pairs.
The external products of these classes have intersection number
$p^j c(p^j)$. The two negative signs cancel. This calculation
motivates the use of a single crossing for both factors.

Fix $0<2h<\log 2$ and write $k_h(v)=(h-|v|)_+$. The analytic object
extracted from the joint system is
\begin{equation}\label{eq:tent}
 B_h(d)=\sum_{p\in\mathcal P}\sum_{j\ge1}
       \frac{L_p\,c(p^j)}{p^{j/2}}\,k_h(d-jL_p),\qquad d\ge0 .
\end{equation}
Each sum is locally finite. The weight $k_h(d-jL_p)$ is the length
of the overlap of $(0,h)+jL_p$ with $(d,d+h)$, as shown in
Figure~\ref{fig:tent}. A uniform bound in
$d$ at one fixed $h$ suffices. The formal proof of the final
implication uses $h=(\log 2)/4$.

\begin{figure}[tb]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,>=Latex,font=\small]
  \fill[black!10] (5.14,0.26) rectangle (6.00,1.40);
  \draw[->,thin] (-.15,0) -- (7.83,0) node[above] {$t$};
  \foreach \p in {0,1.90,4.10,5.14,6.00,7.04}
  { \draw (\p,.045)--(\p,-.055); }
  \node[below] at (0,0) {$0$};
  \node[below] at (1.90,0) {$h$};
  \node[below] at (4.10,0) {$jL_p$};
  \node[below] at (5.04,0) {$d$};
  \node[below] at (6.00,0) {$jL_p+h$};
  \node[below] at (7.18,0) {$d+h$};
  \draw[line width=1pt] (0,.54)--(1.90,.54) (5.14,.54)--(7.04,.54);
  \draw[line width=1pt] (4.10,1.12)--(6.00,1.12);
  \draw[->,thin] (.95,.70) to[out=41,in=158] node[above,sloped,pos=.53] {$+jL_p$} (4.68,1.26);
  \draw[<->,thin] (5.14,1.55)--node[above] {$k_h(d-jL_p)$} (6.00,1.55);
  \node at (.95,.28) {$I$};
  \node at (6.52,.28) {$J$};
  \begin{scope}[xshift=9.80cm]
    \draw[->,thin] (-1.23,0)--(1.5,0) node[below] {$v$};
    \draw[->,thin] (0,-.05)--(0,1.8);
    \fill[black!10] (-1,0)--(0,1.28)--(1,0)--cycle;
    \draw[thin] (0,0)--(0,1.28);
    \draw[semithick] (-1,0)--(0,1.28)--(1,0);
    \node[below] at (-1,0) {$-h$};
    \node[below] at (1,0) {$h$};
    \node[above left=-1pt] at (0,1.28) {$h$};
    \node[right] at (.45,1.1) {$k_h$};
  \end{scope}
\end{tikzpicture}
\caption{A common displacement of the two phase coordinates. The
shaded overlap on the left gives the value of the tent function on
the right at $v=d-jL_p$.}\label{fig:tent}
\end{figure}

\subsection{How the two results fit together}
The proof has a natural division at Theorem~\ref{thm:A}. Sections
\ref{sec:common}--\ref{sec:readings} construct the joint system.
The two actions share the real coordinate of a restriction family,
so a band of length $h$ has the same size whether one or both
actions are observed. Section~\ref{sec:inequality} identifies the
measure on the phases. The essential point is to prove translation
invariance before using the distribution of the traces.

In Sections~\ref{ineq:bands} and~\ref{sec:tests} we test the
intersection inequality on two bands. The phase function
$U(g)=\operatorname{Re}g_1\operatorname{Re}g_2$ on
$\mathrm{SU}(2)^2$ has mean zero. Its correlation with translation
by the two Frobenius phases is $c(p^j)/64$. This separates the
mixed term in \eqref{eq:tent} from the scalar term, but the
intersection inequality is one-sided. Section~\ref{sec:scalar}
uses positivity and an even Fourier integral to obtain the
missing lower bound for the scalar term. Applying both mixed signs
then bounds \eqref{eq:tent} in absolute value.

Finally, the Laplace transform of $k_h$ has no zero in its open
right half-plane. Section~\ref{sec:rankin} uses this fact to
deduce \eqref{eq:line}, then recovers the sharp cutoff in
\eqref{eq:one} by taking differences of an integrated explicit
formula. Readers interested in this last implication can start
with Corollary~\ref{cor:window} and the analytic data of
Proposition~\ref{prop:analytic}.

\section{Arithmetic and automorphic inputs}\label{sec:sources}

We specify the hypotheses in Theorem~\ref{thm:B}. They have been
grouped according to the objects that must be chosen together.
The formulas below give their mathematical content. The formal
types, including the realizations of the representations, are
identified in Appendix~\ref{sec:formal}.

\subsection{The classical input \texorpdfstring{$\mathrm C$}{C}}
Use the classification of the thirteen rational CM $j$-invariants
\cite[Table~1]{Zy} and the following point-count criterion.
Rationally isogenous curves have equal point counts at every common
good prime. Conversely, equality on a set of common good primes of
Dirichlet density one implies an isogeny over $\mathbb Q$
\cite[\S\S 2.1, 4.1]{HP}.
We also use modularity in the following form. Each curve admits a
weight-two cusp form on $\Gamma_0(N)$, orthogonal to the old space,
whose full $L$-series agrees with that of the curve, with
$p\nmid N$ exactly at the primes of good reduction
\cite[Th.~A]{BCDT}, \cite[Props.~1.53, 1.56]{DDT},
\cite[\S7.5]{RS}. In particular the coefficients are fixed at the
bad primes as well. For an attached normalized newform $f$, write
$a_f(n)$ for its Fourier coefficients. Its unitary series has
coefficients $a_f(n)/\sqrt n$.

\begin{lemma}\label{lem:twist}
Under $\mathrm C$, if $E_1$ has no complex multiplication, a
geometric isogeny between the curves exists if and only if there
are an integer $q\ge1$ and a character $\chi$ modulo $q$ with
$\chi^2=1$ on units such that, outside a finite exceptional set,
\begin{equation}\label{eq:twist}
       a_{1,p}=\chi(p)a_{2,p}
       \qquad (p\in\PPgood,\ p\nmid q).
\end{equation}
The trivial character is allowed.
\end{lemma}

\begin{proof}
If the curves are geometrically isogenous, their geometric
homomorphism group, tensored with $\mathbb Q$, is a line.
Galois acts through a sign on the integral lattice in this line.
The corresponding quadratic character of $\mathbb Q$ is represented
by a Dirichlet character. Twisting the target by it makes a nonzero
homomorphism Galois invariant. Descent and the point-count criterion
give \eqref{eq:twist}. Conversely, twist $E_2$ by the character in
\eqref{eq:twist}. Outside finitely many primes its trace is that of
$E_1$. Apply the converse criterion and undo the twist over
$\overline{\mathbb Q}$.
\end{proof}

For a non-CM curve all geometric endomorphisms are rational.
Consequently it has no nontrivial quadratic self-twist. Indeed an
isogeny to such a twist would give a nonzero endomorphism on which
Galois acts by a nontrivial sign. Dihedral induction would supply a
self-twist \cite[Prop.~2.3.1(2)]{R}. Since the two central characters
are trivial, a twisting character relating the two automorphic
representations would have square one. The lemma therefore verifies
the non-dihedral and non-twist hypotheses for our pair. It also
excludes contragredience, since the two forms are self-dual.

\begin{example}\label{example:pair}
Consider the pair
\[
      Y^2=X^3-3X+1,\qquad Y^2=X^3-2X+1.
\]
Their $j$-invariants $2304$ and $55296/5$ lie outside the CM list.
For $p>81$ with $p\equiv2\pmod 9$, both equations have good reduction.
The second cubic has the root $1$. If $x$ were a root of the first,
write $x=z+z^{-1}$ in $\mathbb F_{p^2}$ by solving
$z^2-xz+1=0$. Then $z^3+z^{-3}=-1$, so $z^3$ has order three
and $z$ has order nine. This contradicts $9\nmid p^2-1$.
Negation on the first curve thus fixes only the point at infinity,
whereas the second group has even order. The two traces have opposite
parities. Dirichlet's theorem supplies such a prime outside any given
finite set and prime to any chosen modulus. This rules out
\eqref{eq:twist} in either order, as in
\cite[\leanid{OriginalExample.eligible}]{LeanPair}.
\end{example}

\subsection{A common table \texorpdfstring{$\mathrm B$}{B} at finite places}
The indices for the local data are normalized primitive expansions
attached to non-CM elliptic curves. For each prime $p$ fix a single
space of unitary supercuspidal classes of degrees one and two with
duals, unramified unitary twists and their central values. Distinguish
the trivial degree-one class. For every index $f$ choose its tempered
blocks $(\sigma_i,m_i)$, retaining repetitions. They satisfy
$\sum_i m_i\deg\sigma_i=2$. Duality permutes occurrences and
preserves the lengths. On a sufficiently far right half-plane,
allowed to depend on $f$ and $p$, the standard factor of these blocks
must equal
\begin{equation}\label{eq:single}
 \sum_{k\ge0}a_f(p^k)p^{-k(s+1/2)}
 =\left(1-\frac{a_f(p)}{\sqrt p}X+
                \mathbf 1_{p\nmid N_f}X^2\right)^{-1},
 \qquad X=p^{-s}.
\end{equation}
Here $N_f$ denotes the level. The series equality is the compatibility
required of the table. The displayed denominator follows from the
Hecke relations. For the tempered local interpretation see
\cite[Th.~2.1.1]{BLGGT} and \cite[Lemma~1.4]{TY}.

For clarity, consider a pair of blocks $(\sigma,m)$ and $(\tau,n)$.
If $\tau$ is an unramified twist of $\sigma^\vee$, take all the
parameters $u=\chi(p)$ for which
$\tau\simeq \sigma^\vee\otimes\chi$. Count each distinct parameter
once for this pair of occurrences. The inverse roots contributed are
\begin{equation}\label{eq:blocks}
 u\,p^{-\delta_b},\qquad
 \delta_b=(m+n)/2-b,\qquad 1\le b\le\min(m,n).
\end{equation}
Otherwise this pair contributes no roots. This is the discrete-series
block formula with the contragredient in the twist comparison
\cite[App.~A, (A.5)]{Bru}, \cite[Th.~9.1]{KM}. The shifts depend on
the block lengths. Two split multiplicative factors, for instance,
give $p^{-1}$ and $1$. Multiplying only the visible roots of
\eqref{eq:single} would lose the latter. At a common additive prime
the two single standard factors can both be $1$ while the paired
factor depends on the classes. This is why the same table is used
in both analytic assertions.

\subsection{Prime estimates and continuation
  \texorpdfstring{$\mathrm T(\mathrm B)$}{T(B)}}
Here are the specializations of \cite[Ths.~2.1(2), 3.1 and
Prop.~6.2]{T}. The prime estimates apply to non-dihedral pairs
unrelated by twist, with infinitely many common unramified primes.
For our forms these are exactly $\PPgood$. Write
\[
 t_{i,p}=\frac{a_{i,p}}{2\sqrt p},\qquad
 d\STlaw(t)=\frac2\pi\sqrt{1-t^2}\,dt\quad(-1\le t\le1).
\]
Let $\pi_{\rm g}(x)$ count the primes in $\PPgood$ up to $x$, and let
$Q=(63N_1/4)(63N_2/4)$, the product of the two analytic conductors
in the convention of \cite[(3.1)]{T}. If $I,J\subset[-1,1]$ are
closed intervals and $x\ge2$ with $\pi_{\rm g}(x)>0$, we require
\begin{equation}\label{eq:ST}
 \left|
 \frac{\#\{p\in\PPgood:p\le x,\ t_p\in I\times J\}}
      {\pi_{\rm g}(x)}
       -\STlaw(I)\STlaw(J)\right|
 \le c_7\frac{\log(Q\log x)}{\sqrt{\log x}} .
\end{equation}
Here $t_p=(t_{1,p},t_{2,p})$. The constant is fixed before either
interval and the cutoff.
For the second, put
$U_m(\cos\theta)=\sum_{r=0}^m\exp(i(m-2r)\theta)$.
Take
\[
 (m,n)\in\{(1,1),(2,0),(0,2),(2,2)\},\qquad M=\max(m,n).
\]
For suitable $c_6,A_0>0$, common to these four choices, and $x\ge2$,
we use
\begin{equation}\label{eq:Smp}
\begin{split}
 &\left|\sum_{\substack{p\in\PPgood\\p\le x}}
       U_m(t_{1,p})U_n(t_{2,p})\right|\\
 &\quad\le A_0x\bigl(M^2\log(3QMx)\bigr)^6
 \exp\!\left(-\frac{(c_6/8)\log x}
 {M^2\log(3QM)+M\sqrt{c_6\log x}}\right).
\end{split}
\end{equation}
Both estimates use trivial central characters and the second uses
the trivial ray class character. In particular $U_0=1$ leaves the
set of primes unchanged. The role of the zero indices is discussed
in Appendix~\ref{sec:formal}.

The last assertion has a different domain. Whenever duality is
excluded by the traces, take the degree-four Rankin--Selberg
continuation with the local factors prescribed by $\mathrm B$,
including the ramified factors. It supplies a positive conductor
$N$, an entire completion of order at most one, an entire dual
completion with the conjugate local parameters and the same conductor,
and an equation $\Lambda(s)=\varepsilon\Lambda^\vee(1-s)$ with
$|\varepsilon|=1$. In $\operatorname{Re}s>1$ the original function is
\begin{equation}\label{eq:completion}
 \Lambda(s)=N^{s/2}\GamC(s)\GamC(s+1)L(s),\qquad
 L(s)=\prod_p\prod_{r=1}^4(1-\beta_{p,r}p^{-s})^{-1}.
\end{equation}
An analogous product specifies the dual. The $\beta_{p,r}$ are the
roots of \eqref{eq:blocks}, padded with zeros. The usual unitary
weight-two factors at infinity give real shifts $0,1,1,2$.
Indeed the tensor of two weight-one angular parameters splits into
angular frequency two and two characters of opposite parity.
With $\GamR(s)=\pi^{-s/2}\Gamma(s/2)$ and
$\GamC(s)=\GamR(s)\GamR(s+1)$, the product in
\eqref{eq:completion} follows \cite[\S3]{MS}.

\subsection{The lift \texorpdfstring{$\mathrm R(\mathrm B)$}{R(B)}}
For each non-dihedral pair unrelated by twist use the cuspidal
transfer of \cite[Th.~M, parts (C), (Lv), (L$\infty$)]{R}, with
trivial central character and with its standard factors equal to
those above at every place. In the formal input the central
condition is imposed on scalar uniformizers at all but finitely
many primes. In the presence of the local realizations this suffices
for the central character assertion
\cite[\leanid{FinitePlaces.rankin\_iff}]{LeanPair}.
The realization matters here. We use one irreducible
unitary cuspidal representation on a Hilbert space, with a dense
space of right translates of cusp functions. At each finite place the
standard local integral must belong to a local representation
isometrically intertwined with this same action
\cite[Ths.~3.4, 3.6, 3.7]{Cog}. We describe the normalization to
make this compatibility explicit.

Normalize $\mathrm{GL}_4(\mathbb Z_p)$ to have volume one. Let $v$
be a unit newvector of least level $k$ and use the inner product
linear in its second argument. On a right half-plane the integral is
\begin{equation}\label{eq:GJ}
 \int_{\mathrm{GL}_4(\mathbb Q_p)}
 \Phi_p(g)\langle v,\Pi_p(g)v\rangle
         |\det g|_p^{s+3/2}\,dg=L_p(s,\Pi).
\end{equation}
At level zero $\Phi_p$ is the characteristic function of integral
matrices. At positive level require in addition that the first three
entries in the last row lie in $p^k\mathbb Z_p$ and the last entry
be a unit. Weight this characteristic function by
$\operatorname{vol}(K_0(p^k))^{-1}$. The central character is
trivial. These are the test functions of \cite[Th.~1.2]{Hum} with
the spherical case of \cite[Lemma~6.10]{GJ}. The notation $L_p(s,\Pi)$
denotes the local factor and $L_p$ without arguments still means
$\log p$. The full spectral realization is a sufficient way to
provide the orbit of functions required in the formal theorem.

\begin{proposition}\label{prop:analytic}
For a pair as in Theorem~\ref{thm:B}, the inputs above give
\eqref{eq:ST}, \eqref{eq:Smp} and one self-dual completion
\eqref{eq:completion} of the selected lift. With
$c(p^j)=\sum_{r=1}^4\beta_{p,r}^j$ at all primes, the coefficients
are real, agree with \eqref{eq:c} at good primes and satisfy
$|c(p^j)|\le4$ for $j\ge1$. Moreover
\begin{equation}\label{eq:logder}
 -\frac{L'}{L}(s)=\sum_p\sum_{j\ge1}L_p c(p^j)p^{-js}
                       \qquad (\operatorname{Re}s>1).
\end{equation}
\end{proposition}
\begin{proof}
Lemma~\ref{lem:twist} and the self-twist argument verify the
respective domains. At each prime compare the continuation and
standard factors on the intersection of their right half-planes.
Equality there identifies the denominator polynomials since $p^{-s}$
takes infinitely many distinct positive values. No uniform choice of
local comparison half-plane is needed. At a good prime the roots are
$\exp(i(\pm\theta_{1,p}\pm\theta_{2,p}))$ with independent signs.
At the other primes \eqref{eq:blocks} has $|u|=1$ and $\delta_b\ge0$.
Duality permutes the blocks and conjugates the multiset of roots,
giving reality. The two absolutely convergent products and their
archimedean factors agree with the dual ones on
$\operatorname{Re}s>1$. Analytic uniqueness gives
$\Lambda^\vee=\Lambda$. Logarithmic differentiation there is
justified by locally uniform absolute convergence, proving
\eqref{eq:logder}. This identifies the completion without changing
either the lift in \eqref{eq:GJ} or the function in
\eqref{eq:completion}.
\end{proof}

\section{A common restriction and two section actions}\label{sec:common}

The two curves have separate sets of elliptic coordinates and a
single real coordinate. The latter records the logarithm of the
frequency. This distinction matters even for ranks. Two independent
restriction families of scalar width $w>0$ and multiplier one would give
a tensor product of rank $w^2$. We need rank $w$, with both systems of
sections acting on it. This is the common scalar width in Chen's
construction for several types of elliptic coordinates
\cite[Prop.~3.1]{Chen1}. Here the two matrix widths contribute the
separate determinant factors of Proposition~\ref{common:family}.

\subsection{Arithmetic categories and restriction maps}
We recall the conventions of \cite[Chs.~4--6]{A} used below.
The arithmetic category $\mathcal C$ and the generic category
$\mathcal G$ are abelian tensor categories related by an exact
symmetric monoidal functor $\eta\colon\mathcal C\to\mathcal G$.
Rank is real valued, additive in exact sequences, multiplicative
under tensor product and preserved by $\eta$. Degree is additive
on $\mathcal C$. A rank-zero object in $\mathcal C$ is torsion.
A \emph{bundle} is an object with no nonzero torsion subobject.
If $A$ is a bundle, then
\[
 \deg(A\otimes B)=|A|\deg B+|B|\deg A .
\]
A \emph{neutral} bundle has degree zero and all its subobjects have
nonpositive degree. Tensoring with such a bundle multiplies both
rank and degree by its rank.

A \emph{cut} in $A$ is a subobject of its generic fiber $\eta A$.
It is rational if it is the generic fiber of a subobject of $A$.
Among representatives of a rational cut $U$ there is a unique
saturated one $\widetilde U$, characterized by the condition that
$A/\widetilde U$ is a bundle. We put $\deg U=\deg\widetilde U$.
For a pair of cuts in a fixed ambient object put
\[
 d(U,V)=|U|-|U\cap V|,\qquad
 d_{\rm r}(U,V)=d(U,V)+d(V,U).
\]
The first quantity is directed. The second is the rank metric. In
the dual description, imposing conditions corresponds to taking their
join. The height of a rational dual cut is the degree of the associated
saturated quotient in the original description. Rank is modular and
height is submodular. A flag $f$ is a decreasing family of cuts indexed
by a real threshold. On a space of rank one we write $\tau f$ for
the integral of a flag $f$ with respect to its rank distribution.
The joint upper tails of two flags are the ranks of intersections of
their strict levels.

The realization theorem \cite[Th.~5.1]{A} places the arithmetic
arrays and their local specializations in these categories.
A strong extension preserves the tensor and exact structures, the
designated specializations, and the slope transforms, including
their finite tilts. We use this last condition when passing a
bound on degrees to a category in which more cuts are available.

The basic maps are evaluations
$T(w)\to S_{I,H}(w)$, with real width $w\ge0$, frequency band
$I=(a,a+\ell)$ of length $0<\ell\le0.54$ and depth $H>0$.
For a restriction family of multiplier $\rho$, the source is
neutral of rank $\rho w$. The target, called a slot, has rank
$\rho\ell H$. Evaluation on finitely many disjoint bands has
generic rank
\[
                   \rho\min\Bigl(w,\sum_i\ell_i H_i\Bigr).
\]
At a place of weight one, reduction over an interval of duration
$D$ gives a length equal to $D$ times the rank. After reduction,
two bands separated by a multiple of $\log p$ can be related
by a crossing. We give the precise duration constraint in
\eqref{eq:allowed}. The full restriction laws are those of
\cite[\S6.1]{A}.

\subsection{The coefficient space and the common lift}
Choose realizations of $E_1,E_2$ over $\mathbb Q$ and their division
towers. We may shrink the set of common good primes to a cofinite set
$\mathcal P$ on which both realizations have the prescribed traces,
the initial colour field is unramified, and the auxiliary curve of
\cite[Ch.~8]{A} has good reduction with the required local data.
The same construction works for $E_1=E_2$.

Give axis $i$ a type $\epsilon(i)\in\{1,2\}$. For $g$ axes, positive
integers $R,W$, and a factorial level $l$, the coefficient space is
\[
 V_l=\bigotimes_{i=1}^{g}
 H^0\bigl(E_{\epsilon(i)},\mathcal O(lR[O_{\epsilon(i)}])\bigr),
 \qquad \dim V_l=(lR)^g .
\]
Here $O_j$ is the origin of $E_j$ and the empty product has dimension
one. At a fixed search stage let $K$ be the Galois closure of the compositum
of the colour field and the division fields required by all the axes.
No linear disjointness enters the count. For a common array with
different coefficient fields one can equalize the products of field
degree and copy number by taking integral multiples. With $c$ copies,
the normalizing weight is $(lR)^g W[K:\mathbb Q]c$. The resulting
rank of the whole space is one.

Apply simultaneous approximation \cite[Thm.~4.1]{A} with one choice of
bases, embeddings, roots and rounding for the complete coefficient
array. The resulting exact functor at each finite place preserves
length and respects translation and subdivision. For the predicate in
part~(2) of that theorem the width must exceed $h\log 2$, where $h$
is the thickness. Its reduction lies in the local kernel. We use the
assertion of surjectivity and full kernel only under the stronger local
width condition $w>h\log p$ at a place over $p$. The fixed-field construction
\cite[Prop.~6.17]{A} supplies the restriction maps. For an integral
coefficient matrix $D$ of admissible growth and its width increment
$s$, these maps satisfy
\begin{equation}\label{common:matrix}
 e_{w+s}D_{\rm source}=D_{\rm slot}e_w .
\end{equation}
Both sides multiply by the same matrix in the local quotient. A matrix
on one block has the identity on the other. In particular the change
of colour and the change of point labels under a Frobenius translation
occur at the same place in both blocks. The common Gaussian lift $G$
preserves the flag metric and sends each flag $f$ to one with centred
normal score of variance $\|f\|^2=\tau(f^2)$. The tuple lifts on
$2^k$ copies recover $G$ on constant tuples and use the average of
the squared norms as variance.

Here is the rank calculation underlying the mixed array. Prescribe jets
at distinct points of one axis, of total order $b$. The kernel is the
space of sections of a line bundle of degree $lR-b$. Its dimension is
$(lR-b)_+$, up to a possible extra dimension for a trivial bundle of
degree zero. Thus for two prefixes of limiting fractional lengths
$x,y\in[0,1]$ the limiting intersection rank in the dual, divided by
$lR$, is $\min(x,y)$ for identical points and $(x+y-1)_+$ for distinct
points. Choose a basis adapted to these two flags on each axis and
tensor the bases. Rectangles then have the product of the side
fractions as relative rank. For a downward closed union of rectangles,
triangular changes in the jet bases preserve the selected row space.
This also proves compatibility with \eqref{common:matrix} for unused
axes. The argument uses only two flags at a time on an axis.

\subsection{Selection before the tests}
Proposition~6.24 of \cite{A} concerns the two mass-one spaces specified
there. Choosing a cut for each curve separately would give no rule for
intersecting levels from different curves. We describe how the search
and the local comparisons of that proposition apply to the mixed array.
The detailed array and comparison lemmas are in
\cite[\texttt{TrialMass}, \texttt{BinPanels}, \texttt{NorthEdge},
\texttt{BinArray}]{LeanPair}.

In each column of the array the generators are simplex flags on
bands, digit flags and constants. For a simplex flag fix a Galois
subfield $L$ of the colour field, a colour in
$\operatorname{Gal}(L/\mathbb Q)$ and a tuple of $L$-rational points.
Take a band $I$ and thickness $h>0$ with $0<|I|\leq 0.54$ and
$h|I|\leq W$. The density on this colour is $1/(W[L:\mathbb Q])$.
The score on the band, or on a prescribed subinterval of it, is
\[
 \left(1-u/h-\sum_i y_i/b_i\right)_+
\]
and vanishes elsewhere. Here $u$ is depth, $y_i$ is the jet coordinate
and the sum runs over active axes with apertures $b_i>0$. In the
inner search only the position of the band may vary for this
generator. All the data, including the point tuple, may vary between
columns. Digit flags come from successive truncations at a fixed prime
that is eventually unramified in the coefficient fields of the column.
Close this class under finite joins, constant shifts and positive
dilations.

\begin{lemma}\label{common:selection}
For the mixed array there is a common choice of scales $\Lambda>0$
and cuts $C$ of eventually positive rank, made before the bounded
tests. Along the search ultrafilter,
$\mathfrak h(C)/(\Lambda|C|)\to0$. Restriction of the Gaussian lift
$Gf/\Lambda$ to $C$, with rank divided by $|C|$ and clipping to a
fixed interval containing the test range, gives a limiting flag $Sf$.
For uniformly bounded
first-space tests $f,g'$ independent of the scale indices and every
real $a$ one has
\begin{align}
 \tau\min(Sf,a)+\tau(Sg'-a)_+
   &\leq \tau(\bar f\vee\bar g'),\label{common:tail}\\
 \tau(Sf-a)_+&\leq\tau(\bar f-a)_+ .\notag
\end{align}
The bars denote first-space limits. On the generated class, $S$
preserves the joint upper tails of every pair and commutes with the
generating operations.
\end{lemma}

\begin{proof}
We give the normalizations, since a separate normalization in either
block would change the conclusion. Put $N=4^n$, $T=N^{100(g+1)}$.
There are $g+1$ search coordinates, including coordinate zero for the
band and depth. At the auxiliary scales $j_i$ put $s_i=n^{4(j_i+1)}$,
$v_0=(s_0/N^2)^2$ and $v_i=s_i/N$ for $i>0$. In a colour of degree
$D$, the band length and thickness are both $\sqrt{WD}\,s_0/N^2$.
The positive axes have aperture $Rv_i$. The small simplex has first
moment $\mu$ and squared norm $\sigma^2$ given by
\[
 \mu=\frac{\prod_{i=0}^g v_i}{(g+2)!},\qquad
 \sigma^2=\frac{2\mu}{g+3},\qquad
 \Lambda=\frac{T\mu}{\sigma},\qquad
 K_i=\frac{(g+3)T^2}{2v_i}.
\]
These follow by integrating its upper tail
$(1-x)^{g+1}\prod_i v_i/(g+1)!$ for $0<x<1$.

For each elliptic axis use the $2$-power torsion list of size $NT^2$.
Coordinate zero has $N^4T^2$ labels for band positions. For every
label tuple the displacement is sampled in $n$ bins, each containing
$T^2n^8$ offsets. Take the join $C(z)$ of the high levels of the
lifted simplices at $\sigma(T+z/T)$ over these finite choices,
and put $C=C(0)$. For fixed labels the rank of the join in one bin
is $q_n(z)$, independent of the bin by the Gaussian Gram calculation.
Write $D_r=nq_n(0)\prod_{i=r}^{g}K_i$. The search estimate
\cite[Lem.~6.25 and its proof]{A} uses a direct sum in each successive
quotient of a flag. To verify it here, complete distinct prefixes on
the current axis to total length $R$. They fill the axis by the jet
calculation. At both endpoints of a previously chosen cell the
intersections with the prefixes have total rank equal to that endpoint
and form a direct sum. Taking the quotient of the two decompositions
gives the required sum on the cell. The reverse ordering for a fresh
point follows from the distinct-point prefix formula. For coordinate
zero use the disjoint-band rank formula. These checks give the search
estimate on the mixed array without positing a joint Gaussian law for
arbitrary lists of flags.

More explicitly, let $L\leq a\leq U$ bound both tests, set
$H_f=Gf/\Lambda$, and write
\[
 I=\int_L^a d(C,[H_f\geq t])\,dt+
      \int_a^U d(C,[H_{g'}\geq t])\,dt .
\]
The integrated estimate gives $I/D_0\geq U-\tau(f\vee g')-o(1)$.
Taking both tests zero and $[L,U]=[0,1]$ gives $|C|/D_0\geq1-o(1)$.
At height $z$ the same argument gives a lower bound
$q_n(z)/q_n(0)-o(1)$ for $|C(z)|/D_0$. This ratio of bin ranks tends
to $e^{-z}$.

For the reverse inequality use the successive joins in which the first
$r$ coordinates have been transferred to fixed labels. Let $m_r(z)$
be their ranks divided by $D_r$ for $0\leq r\leq g$. At the last step
use the upper bound $m_{g+1}(z)=q_n(z)/q_n(0)$. The local comparison
gives, for every fixed mesh $t_0<\cdots<t_b$,
\begin{equation}\label{common:mesh}
 \sum_{i<b}(t_{i+1}-t_i)m_r(t_{i+1})
       \leq m_{r+1}(t_0)+o(1).
\end{equation}
We recall the accounting in this step. In local height units let $V$
be a new layer with $H(V)\leq|V|+\varepsilon$ and
$|Y|\leq H(Y)+\varepsilon$ for $Y\leq V$. Submodularity gives
\[
 H(Z\vee V)\leq H(Z)+d(V,Z)+2\varepsilon .
\]
Consequently a batch costs at most its increase in rank plus twice
the sum of its errors. For its join $P$ the excess intersection
inequality improves the rank term to
\[
 (1-\textstyle\sum_v\lambda_v h_v)d(P,Z)
       +\sum_v\lambda_v d(P_{v,h_v},Z_{v,h_v}),
\]
where the $h_v$ are comparison durations and $\lambda_v$ are the place
weights in the same units. The comparison is made once at each place.
The old layers are then inserted in reverse mesh order. For an old
layer $V$ at step $i$ and $U'\geq P$, the release estimate bounds
$(t_{i+1}-t_0)d(V,U')$ by a fixed multiple of
$H(U')-H(U'\vee V)$ plus the local error. Heights telescope, and
summation by parts changes the coefficients to $t_{i+1}-t_i$.
After division by $D_r=K_rD_{r+1}$ the resulting rank error is at
most $(t_b-t_0)m_{r+1}(t_0)/K_r$ in addition to the summed local
errors. The one-axis comparisons of
\cite[\texttt{BinCredit}, \texttt{BinDrive}]{LeanPair} make the latter
$o(1)$ for each fixed mesh. Starting at the terminal bin bound, a
one-step mesh gives boundedness at the preceding stage, so $K_r\to
\infty$ absorbs the rank error successively. This proves
\eqref{common:mesh}.
The first step translates the common band. Each later step changes
points on just one axis, with identities on the others. At a fixed
size the height bounds involve finitely many field and jet constants.
One left translation makes all their exponentially decaying terms
meet the chosen bounds simultaneously. Indeed, for a small simplex
$F$ the height of $[GF\geq\sigma T]$ is
$\mathfrak h(F)e^{-T^2/2}/(\sqrt{2\pi}\sigma)$ by
\cite[(6.97)]{A}. Submodularity bounds the height of the join by the
sum of these heights. Choosing the translation before the tests gives
$\mathfrak h(C)\leq(2/n)\Lambda |C|$ eventually.

A one-step mesh bounds every $m_r(z)$ by $m_{r+1}(z-1)+o(1)$.
Take pointwise ultralimits $M_r$. Monotonicity and
\eqref{common:mesh} give
$\int_a^\infty M_r(t)\,dt\leq M_{r+1}(a)$. The lower bound at $r=0$
therefore propagates to all $r$. Since $M_{g+1}(a)=e^{-a}$, descending
induction gives equality everywhere. A strict excess at any point
would give a strict excess on an interval to its left. In particular
$|C|/D_0\to1$.

Now integrate the two directed gaps with rank normalized by $|C|$.
The layer integral is $U$ minus the left side of \eqref{common:tail}
for the clipped flags. The lower clipping error, uniformly for fixed
input bounds, is $o(|C|)$ by the tail estimate of
\cite[\texttt{TrialMass}, \texttt{TrialPeak}]{LeanPair}. Passing to
the limit proves the first estimate, and taking the constant $a$ as
first test gives the second. For a generator the
same local comparisons, with a threshold cut carried along at every
step, give the reverse estimate for the positive part
\cite[\texttt{NorthEdge}, \texttt{TrialPair}]{LeanPair}.
Taking right derivatives in $a$ recovers the marginal laws.

We recall why this suffices for joins \cite[\S6.34]{A}. The order
comparison for a generator and an upper bound gives
$Sf\vee Sg'\leq S(f\vee g')$. After shifting one flag, the trace
bound gives an upper bound on every positive-part moment
$\mathbb E(X-Y-a)_+$ by its first-space counterpart, where $X,Y$
have the pair law of the images. Integrate in $a\geq0$ in both orders
to bound $\mathbb E(X-Y)^2$. The sum comparison of \cite[(6.129)]{A}
gives the analogous bound for $\mathbb E(X+Y)^2$. The sum of the
two second moments is fixed by the marginal laws, so both bounds
are equalities. Applying this to all positive dilations gives equality
of the laws of positive linear combinations and hence, by bounded
support, of the pair laws. The comparable joins now have equal trace,
so they agree. The order comparison passes to their join, giving
the induction.
For varying arrays one takes the iterated ultrafilter over the columns
and their search indices. The bounds are common, while the eventual
threshold in a column may depend on the column.
\end{proof}

\subsection{The two matrix widths}
We give a finite-support description. Write $A,B$ for the actual
rational symmetric widths, extended by the identity on unused axes.
Equivalently, record only their deviations from the identity. Set
$\Delta(A)=\det A$ for $A$ positive definite and $\Delta(A)=0$
otherwise, with empty determinant one. A wall of thickness $a$ and
row $v$ adds $a v^{\mathsf t}v$ to one matrix. Its integer label
specifies the translate of the divisor. A digit step changes only the
scalar width. A restriction family of multiplier $\rho$ has source
rank $\rho w_+$ and evaluation slots $S_{I,H}(w)$ of rank
$\rho H|I|$, with the restriction and local comparison maps of
\cite[\S6.1]{A}. The label of a slot includes the scalar width even
when the source is zero.

\begin{proposition}\label{common:family}
The mixed construction gives a family $X(A,B)$ of multiplier
$\Delta(A)\Delta(B)$ with commuting wall maps in the two blocks.
Both orientations are realized on the same objects. The two
one-block packet systems have fixed bounds $k_1,k_2$ in the sense
of \cite[\S\S6.2--6.3]{A}, with the multiplier of the other block
included. At positive diagonal widths the two coordinate packets
$U,V$ on a common generic slot $S$ satisfy
\begin{equation}\label{common:rect}
                       |U|\,|V|\leq |S|\,|U\cap V|
\end{equation}
for rational depths strictly between zero and the respective spans.
\end{proposition}

\begin{proof}
The transfer of strict levels \cite[Prop.~6.13]{A} uses two facts
in addition to the pair laws. First, the Gaussian map of the
coefficient array intertwines the minimizers of the height functional
with a flag term and a local charge, for every finite set of places
and all bounded first flags \cite[\texttt{TrialTransfer}]{LeanPair}.
Second, on normalizing rank by $|C|$ and height by $\Lambda|C|$,
Lemma~\ref{common:selection} gives vanishing height of the restricted
ambient and the two trace bounds. The resulting equality of relaxed heights concerns the
paired strict cuts. Local transversality over a common base and
inclusion of levels are transferred with the finite-height conditions
of \cite[\texttt{TrialTransfer}]{LeanPair}. We detail the further
calculations needed to turn this assertion into one about both blocks.

Apply the preceding construction at initial scalar budget $W^2$
in place of $W$. A pair of
matrix indices contributes fractions $\rho_1,\rho_2$. For a digit
index of weight $b$ the residual mass is
$r=\rho_1\rho_2(W^2-b)_+$. The joint coefficient matrix is the exterior
product of the two blocks, followed by a single digit truncation.
The projection to the residual space is epic and has kernel of rank
$1-r$ and cost zero. Indeed, each factor is onto and the two growth
costs add and tend to zero. The digit kernel is included first.
For each subsequent wall, testing the new jet rows gives a lower
bound on the increment in codimension. Projection gives the matching
upper bound, which identifies the actual kernel
\cite[\texttt{BlockWorld}, \texttt{BlockGain}]{LeanPair}.
Pullback preserves cost. In a fixed admissible sector it adds
$t(1-r)$ to the specialized intersection length at duration $t$,
the contribution of the common kernel.

For clarity, let $\lambda$ be the scale of one finite index set.
The pair of indices at widths $A,B$ has
$\rho_1=\lambda\Delta(A)$ and $\rho_2=\lambda\Delta(B)$. The second
index uses scalar width one. Adding a digit of weight $W^2-W$ at
a fixed $q\in\mathcal P$ to the first index gives
$b=(W-w)+(W^2-W)$. Thus each pair contributes
\[
                  \lambda^2\Delta(A)\Delta(B)w_+ .
\]
The number of pairs times $\lambda^2$ tends to one. The shift of an
index along an edge is injective and adding the label of that edge
to the shifted index recovers the original index. Consequently
compositions with equal total labelled step agree. This proves the
mixed square. A finite nonempty intersection of images is computed
by taking the coordinatewise maximum of the required vanishing
orders and digit indices, since the corresponding dual conditions
are joined. In the empty case take the full target. Completing the
restriction families gives $X(A,B)$, with the zero object used at
zero multiplier \cite[\texttt{BlockPace}, \texttt{BlockStock}]{LeanPair}.

A point packet of span $a$ is the decreasing family of cuts left
after imposing jets at a given point, from the full slot at depth
zero to zero at depth $a$. Disjoint sets of point labels whose
combined depths add to $a$ give complementary packet intersections.
For a primitive row $v$ at positive width $A$ the span is
$(vA^{-1}v^{\mathsf t})^{-1}$. To compare one row of each type,
choose adapted coordinates in the two blocks separately. Even if
the row numbers coincide, the coordinates are distinct. In a base
box of height $H$, the two tests $u+\beta y_i<H_i$ with $\beta>0$
contain a rectangle of relative volume at least
\[
 \prod_{i=1}^2\min\left(1,\max\left(0,
                     \frac{H_i-H}{\beta a_i}\right)\right).
\]
This calculation uses the same band in all three boxes, at scalar
width large enough for each box. The comparison of the three cuts
in \cite[\texttt{BlockMixedChart}, \texttt{BlockCrossLower}]{LeanPair}
transfers the bound to the common quotient. For fixed interior depths
$d_i$, put $H_i=\beta d_i$. First take the scalar width sufficiently
large for these boxes and transport the estimate by the restriction
maps, then let $\beta$ tend to infinity. Writing $x_i=d_i/a_i$,
the lower bound for the intersection of the dual conditions becomes
$x_1x_2$ in relative rank. Hence the intersection of their primal
kernels has relative rank at least $1-x_1-x_2+x_1x_2$, giving
\eqref{common:rect}. The complementary packet
bound forces equality for a complementary pair by adding the two
inequalities. The separate triangle and grid estimates use the
same-block constructions on each side, with the other factor acting
as a multiplicity \cite[\texttt{BlockAngle}, \texttt{BlockConeRun},
\texttt{BlockUnitInput}]{LeanPair}. The two constants have the form
$k_i=2+4C_i$, where $C_i$ is the corresponding grid bound before
packet recovery.
\end{proof}

\subsection{Transport of a section action}
A marking of a block associates to each division-tower section of
rational grade $J$ a map from width $A$ to $A+J$. It respects the
unit, addition, products, scalars, walls and point packets. For a
basepoint-free pencil of step $J$, the two maps into $A+2J$ span
the target when the object at $A$ is nonzero. The difficulty in
installing a second marking is to retain the first through the
successive subquotients. Chen obtains commuting section actions for
all types in \cite[Prop.~4.1]{Chen1}. The rank calculation below is
the two-block counterpart of \cite[(4.1)]{Chen1}.

\begin{lemma}\label{common:passive}
Let $D$ be a matrix of paths in a diagram of the first block whose
arrows intertwine the walls of the second. On a fixed finite support
of the second block,
\[
             |\operatorname{im}D_B|
                =\Delta(B)|\operatorname{im}D_{\mathbf 1}|.
\]
The same multiplier holds for lengths of projected linear solution
spaces, their intervals and the defects of candidate graphs.
\end{lemma}

\begin{proof}
Along a rational rank-one direction of span $a$, two differently
labelled walls with thicknesses summing to $a$ split the target
\cite[Lem.~6.2]{A}. Since the splitting respects the whole diagram,
the rank of the path matrix is additive on this splitting. So is
the determinant, by the formula $\det(B-tv^{\mathsf t}v)
=\det B(1-t/a)$. These splitting identities determine the ratio
to the value at the identity. Indeed, rational subdivisions give
proportionality along each such direction. A sufficiently large
rational scalar matrix dominates both $B$ and the identity, and
rational elimination expresses the two positive differences as
sums of positive rational rank-one steps.
If $B$ fails to be positive definite all vertices have rank zero.

For $Dx+Ey=0$, projecting away $y$ gives a cut of length
$|\ker(D,E)|-|\ker E|$. Intersections, sums and compositions can
all be expressed using additional variables. For a candidate graph
$U\subset X\oplus Y$ the defect is
\[
 |\ker(\pi_X|_U)|+|\operatorname{coker}(\pi_X|_U)|
                  =|U|+|X|-2|\pi_X U|.
\]
The assertion follows by subtraction. In particular an error tending
to zero at the identity tends to zero at every fixed rational $B$,
even when the number of auxiliary variables varies with the stage
\cite[\texttt{PacedPricePath}, \texttt{PacedPriceFormula}]{LeanPair}.
\end{proof}

\begin{proposition}[Simultaneous markings]\label{prop:marked}
For any two elliptic Weierstrass equations over $\mathbb Q$ there are
two sequences of trials in a single strong extension of the arithmetic
category. Their supports are disjoint across the two sequences for
every pair of indices, and their trial widths agree at matching
indices. At each stage there is one pair of marked families with the
bounds $k_1,k_2$ of Proposition~\ref{common:family}. For every positive
rational diagonal width of the other block each action is defined at
all rational widths of its own block. If $A,B,A+J,B+L$ are positive
rational diagonal widths and $v,w$ are sections of respective grades
$J,L$, the two composites on the common object agree,
\begin{equation}\label{common:square}
 m_{2,A+J}(L,B,w)\,m_{1,B}(J,A,v)
       =m_{1,B+L}(J,A,v)\,m_{2,A}(L,B,w).
\end{equation}
On the evaluation grid, both actions preserve the opposite coordinate
packets at interior rational depths, and \eqref{common:rect} holds.
\end{proposition}

\begin{proof}
Use the mixed pair and a repeated auxiliary pair on the same sequence
of arithmetic stages, with a common choice of $q$. The auxiliary pair
supplies the one-curve tests. It may have its own cut. Move both
families through one strong embedding preserving the coordinate
tables. Symmetrize the mixed family under the product of the two
finite permutation groups, by taking direct sums of relabelled copies
and tensoring on the right with a neutral object of reciprocal rank.
Take a common limit as the finite supports grow. Every fixed finite
permutation occurs eventually. The two systems of maps, the wall
squares, the opposite packet inclusions and the rectangle bounds
therefore pass to the same limit $x$
\cite[\texttt{shared\_source}, \texttt{Duo.build}]{LeanPair}.

For each pair of finite supports enlarge each block to two disjoint
copies of equal size for the auxiliary section construction. Record the costs of
both orientations in one vector, indexed also by the rational width
of the opposite block. At a lower extreme vector an attainable
positive convex combination below it must have both terms equal to
it. In the first direction apply the transfer construction of
\cite[Prop.~8.5]{A}. Its rank consistency conditions follow from
the wall splitting and permutation action on the enlarged blocks.
The separating flags used for the section construction come from
part~(3) of \cite[Thm.~4.1]{A} on the ambient neutral objects.
Lemma~\ref{common:passive} transports the equations
and the graph errors from identity width to every fixed opposite
width. Grading does not increase the combined cost, and extremality
preserves the vector. Interchanging the blocks preserves lower
extremality for the interchanged vector.

In the second application, apply an old section $s$ to every
variable of the defining equations, including the hidden variables.
In the notation of the preceding proof,
\[
           D's_x x+E's_y y=s_{\rm out}(Dx+Ey).
\]
Thus $s$ acts on the projected solutions and on both endpoints of
each interval. The same calculation preserves candidate graphs.
For a pencil, taking kernels in its exact sequence gives left
exactness. The lengths add by Lemma~\ref{common:passive} and the
affine determinant identity, giving surjectivity on the right.
Quotienting by the hidden kernels preserves this exactness. The
packet partition projectors likewise act on the endpoints, hence
descend to the graded quotients. This gives two markings with a
commuting square on the split auxiliary widths, at the original
extreme vector \cite[\texttt{Joint.print\_pair}]{LeanPair}.

To pass from extreme vectors to $x$, the costs of doubly marked
systems form a convex set by direct sum and tensoring with neutral
objects of prescribed ranks. They satisfy the compactness property
used in the domination lemma of \cite[\texttt{Duo.dominate}]{LeanPair}.
Indeed, boundedness on the countable controlling tests for both
orientations permits a common limit retaining the markings, with
each cost at most its limiting upper bound. The domination lemma
now gives a marked system $y$ with costs coordinatewise at most
those of $x$. In particular the original bounds $k_1,k_2$ apply
to $y$. This comparison does not identify $y$ with $x$.

Finally transfer the auxiliary actions back to the requested axes
by the diagonal construction of \cite[Prop.~8.11]{A}. The first
transfer carries the second block's packets and its action. Use
these images as the input of the second transfer. Naturality for
the opposite walls first makes each transferred section a morphism
of wall diagrams. Naturality for these morphisms then carries the
split square to \eqref{common:square}. This order of application
also carries the packet inclusions and the rectangle bound
\cite[\texttt{Moved.exchange}, \texttt{Epoch.marked}]{LeanPair}.
The two trial schedules start with disjoint pairs of axes and add
fresh axes in disjoint sets at equal widths. Apply the construction
once at each stage and fix the grid slot parameter at zero. The
marked families are now fixed before any finite list of trials is
selected.
\end{proof}

\section{Recovery of finite sets of trials}\label{sec:trials}

Fix the two sequences of trials of Proposition~\ref{prop:marked}.
At stage \(l\) both markings are chosen on the same object. We leave
finitely many trials variable, take a limit in \(l\), and then
specialize any of the remaining variables. The difficulty is
that a specialization changes both the argument of a restriction family
and its tensor factor. A comparison of the resulting ranks would give
no map on the point packets. We construct the maps before taking the
limit and specify which of them can be chosen coherently.

Chen \cite[proof of Prop.~6.1, p.~22]{Chen1} compares $n$ copies
at width $m/n$ with $m$ copies at width one and restores the family
in any order. See also \cite[proof of Lemma~D.5, p.~68]{Chen2}
for removal of disjoint trials. Here we compare the rows obtained
by stopping at any prescribed finite set of remaining trials.
For example, one can interchange two steps and change the width
at just one of them. Lemma~\ref{trial:order} makes the two paths
agree, and Theorem~\ref{thm:trials} carries these comparisons to
the windows used in Section~\ref{sec:readings}.

\subsection{Rows and their comparisons}
Write \(S\) for a finite set of axes, \(e_y\) for the diagonal matrix
with a single \(1\) at \(y\), and \(\Delta(A)\) for the determinant on
the indicated support. Widths in a comparison are positive diagonal
rational matrices on that support, with the empty determinant equal
to \(1\). Fixing the width of the second block gives a \emph{row}
\(X\) in the first. It consists of the restriction objects \(X(A)\),
their wall maps, the marked section maps
\(s_X(A,h)\colon X(A)\to X(A+H)\) for sections \(h\) of degree \(H\),
and their point packets. Write \(P^X_y(A)\) for the packet cut in a
slot, suppressing the box, scalar width, torsion label and depth. All
four parameters are retained in an equality of packets. A row of
multiplier \(b\) has rank \(b\Delta(A)\) at \(A\). In the two-block
family \(X(A,B)\) the first row has multiplier \(\Delta(B)\) and the
second has multiplier \(\Delta(A)\).

Write \(X\simeq_{\rm row} X'\) if there are isomorphisms \(f_A\) at
all the indicated widths such that
\begin{equation}\label{trial:row}
 \begin{aligned}
 (f_A)_*P^X_y(A)&=P^{X'}_y(A) &&(y\in S),\\
 f_{A+H}s_X(A,h)&=s_{X'}(A,h)f_A .
 \end{aligned}
\end{equation}
Here \((f_A)_*\) is the image map after evaluation at the slot, and
the second equality requires both endpoints to be admissible. We keep
the original families on their full rational domains. The comparison
in \eqref{trial:row} is asserted on the diagonal domain just specified.
For \(y\in S\) and \(d\in\mathbb Q_{>0}\) put
\(X[y,d](A)=X(A+d e_y)\) on \(S\setminus\{y\}\).
Write \(X\star Q\) for right tensor action by a neutral bundle \(Q\).
These two operations commute. They multiply \(b\) by \(d\) and
\(|Q|\), respectively, where \(|Q|\) denotes rank.

\subsection{The prescribed direct sums}
A trial \(r\) has a vertical axis \(y_r\), positive rational widths
\(a_r,c_r\) in the vertical and horizontal directions and four
two-marker objects \(W_{r,q}\) at unit widths. Write \(H_r\) for the
neutral horizontal bundle. The index \(q\) runs through the four
quaternion basis elements. The repeated trials of \cite[\S9]{A}
use each pair of positive rational squares infinitely often. The
comparison below uses only positivity and a rational presentation
of the selected width. In the notation of
\cite[(9.23)]{A}, set
\[
 D_r=H_r\otimes
 \bigoplus_{(q,\epsilon,\epsilon')\in
       \{1,\mathbf i,\mathbf j,\mathbf k\}\times\{0,1\}^2}
             W_{r,q}^{\oplus4},
 \qquad |H_r|=c_r .
\]
The two binary labels distinguish summands even when their underlying
objects agree. Each \(W_{r,q}\) has rank \(2\), so that
\(|D_r|=128c_r\). For any positive integers \(m_r,n_r\) with
\(n_ra_r=m_r\), choose the neutral summand supplied by scaling and put
\begin{equation}\label{trial:direct}
 \begin{aligned}
 |N_r|&=(128m_rc_r)^{-1},\\
 Q_r&=D_r\otimes N_r^{\oplus n_r},
 &Q_r^1&=D_r\otimes N_r^{\oplus m_r}.
 \end{aligned}
\end{equation}
The identity \(a_r|Q_r|=|Q_r^1|=1\) follows by multiplying
ranks. Both direct sums are formed from the same summand \(N_r\)
\cite[\leanid{M9TrialFactors}]{LeanPair}.

\begin{lemma}\label{trial:one}
For every row containing \(y_r\) there is a comparison
\[
 X[y_r,a_r]\star Q_r
       \simeq_{\rm row} X[y_r,1]\star Q_r^1 .
\]
Both sides have the multiplier of \(X\).
\end{lemma}

\begin{proof}
First take any \(y\in S\) and positive rational \(c,d\). The wall at
label \(0\) of thickness \(d\) and that at label \(1\) of thickness
\(c\) give a map
\begin{equation}\label{trial:split}
 X[y,c]\oplus X[y,d]\longrightarrow X[y,c+d].
\end{equation}
At \(A+(c+d)e_y\) the span in direction \(y\) is \(c+d\).
The critical splitting law for two distinct labels makes
\eqref{trial:split} an isomorphism. Both component maps commute with
the remaining marks and send each remaining packet into the target
packet. These inclusions are equalities for the sum map. Indeed, one
can complete a packet to a full partition on its axis. The images
belong to the corresponding summands, and surjectivity fills every
summand. This is the packet comparison for a surjective map of fans.
Iteration gives
\[
 X[y,a_r]^{\oplus n_r}
 \simeq_{\rm row} X[y,m_r]
 \simeq_{\rm row} X[y,1]^{\oplus m_r}.
\]
Apply this calculation to \(X\star D_r\). For any positive integer
\(v\) the additive comparison isomorphism gives
\[
 Z\star(N_r^{\oplus v})\simeq_{\rm row}Z^{\oplus v}\star N_r .
\]
For two summands this follows by pairing the projections. At each
slot the comparison carries a packet tensored with the full cut to
the sum of the two corresponding packets, and naturality gives the
second equation in \eqref{trial:row}. Induction gives the displayed
comparison for \(v\) summands. Applying it with \(v=n_r,m_r\) proves
the claim. The multiplier assertion follows from \eqref{trial:direct}.
\end{proof}

\begin{example}
Take \(a_r=4/9\), \(c_r=1\), and present the first width as \(8/18\).
Then \(|N_r|=1/1024\). The two tensor factors have ranks \(9/4\)
and \(1\). The common row in the proof is the row of width \(8\),
obtained by adding eighteen widths \(4/9\) or eight unit widths.
This also explains why the fraction need not be reduced.
\end{example}

\subsection{Order of specialization}
To \emph{freeze} a trial means to take one of the two rows in
Lemma~\ref{trial:one}. For a list \(v\) of distinct trials with distinct
available axes, let \(\sigma\) choose the presentation at each step.
Write \(d_r,F_r\) for the resulting width and factor. The object of
the frozen row is
\begin{equation}\label{trial:ordered}
 (\mathcal F_{v,\sigma}X)(A)
 =X\Bigl(A+\sum_{r\in v}d_r e_{y_r}\Bigr)
      \star\Bigl(\bigotimes_{r\in v} F_r\Bigr).
\end{equation}
The product is in list order. Each mark acts with the identity of the
product and each packet is multiplied by its full generic cut.
Indeed, successive shifts add, the two operations commute, and the
restricted determinant of a sum on disjoint supports is the product
of the two determinants. This proves the formula by induction,
including the empty list. Concatenation of lists executes the two
freezings successively.

We use the coloring operation on neutral bundles in \cite{A}. For an
axis \(y\) it gives an entrance isomorphism
\(F\to [F]_y\) to a bundle of the same rank supported in the single
color \(y\). Products of factors with distinct colors commute strictly.
Apply this operation to the \emph{whole} factor, after forming the
direct sums. Acting on the right by the entrance isomorphism satisfies
\eqref{trial:row} since the right-hand cut is full and each marked
arrow acts by the identity on this factor.

\begin{lemma}\label{trial:order}
For a fixed finite set of axes to be frozen, all orders and all
choices of unit substitutions admit simultaneous row comparisons.
One may choose the maps \(f_{\alpha\beta}\) from presentation \(\alpha\)
to presentation \(\beta\) so that at every remaining admissible width
\begin{equation}\label{trial:triangle}
 f_{\alpha\alpha}=1,\qquad
 f_{\beta\gamma} f_{\alpha\beta}=f_{\alpha\gamma}.
\end{equation}
\end{lemma}

\begin{proof}
Use unit widths and the colored factors \([Q_r^1]_{y_r}\) as a
reference. Specializing a comparison at \(y,d\) evaluates its
component at \(A+d e_y\), so comparison is preserved by specialization.
It is also preserved by a common right action. At each step
Lemma~\ref{trial:one} and the entrance isomorphism therefore give
a comparison with the reference. The latter is unchanged by adjacent
interchanges in \eqref{trial:ordered}. Choose one comparison
\(u_\alpha\) to this reference for each presentation and define
\(f_{\alpha\beta}=u_\beta^{-1}u_\alpha\). The inverse and the composite
preserve \eqref{trial:row}. Cancelling the intermediate isomorphism
gives \eqref{trial:triangle} and hence equality of the two paths
around every square of these chosen maps.
\end{proof}

For example, fix two trials \(r,s\) and write \(R_{rs}\) for
the row obtained by freezing \(r\) and then \(s\). A superscript
\(1\) means that the unit presentation is used at \emph{both}
steps. Four of the comparisons in Lemma~\ref{trial:order} are
\begin{equation}\label{trial:sqexample}
 \begin{tikzcd}[column sep=5.7em,row sep=2.9em]
  R_{rs} \arrow[r,"\mathrm{exchange}"] \arrow[d,"\mathrm{units}"']
          & R_{sr} \arrow[d,"\mathrm{units}"]\\
  R^1_{rs} \arrow[r,"\mathrm{exchange}"'] & R^1_{sr}.
 \end{tikzcd}
\end{equation}
Both composites are the map from the upper left to the lower right
in \eqref{trial:triangle}. The same argument works if only one of
the two widths is replaced. The square concerns the chosen maps,
and it makes no uniqueness claim for all row isomorphisms.

\subsection{Both blocks on the same stages}
Denote the initial supports by \(S_1,S_2\), and label the trial axes
by \(y_{i,r}\) on side \(i\). For a finite set \(J\subset\mathbb N\)
put
\[
 S_i(J)=S_i\cup\{y_{i,r}:r\in J\},\qquad
 [l]=\{0,\ldots,l-1\}.
\]
Let \(X_l\) be the simultaneous marking on \(S_1([l]),S_2([l])\).
If \(J,I\subseteq[l]\), freeze the increasing lists \([l]\setminus J\)
and \([l]\setminus I\), in this order, at their original widths.
Denote the resulting marked pair by \(X_l^{J,I}\). For example,
freezing a first-block axis \(y\) at \(d\) with factor \(F\) replaces
the first row at \(B\) by \(X_l(\,\cdot\,+d e_y,B)\star F\). In the
second row the argument \(A+d e_y\) is the fixed parameter. Both rows
see the same right action. The determinant identity
\(\Delta(A+d e_y)=d\Delta(A)\) and \(d|F|=1\) restore the two
multipliers. For the admissible packet depths in each grid box the
cross-block inequality
\[
 |P_1|\,|P_2|\leq |P_1\cap P_2|\,|\text{slot}|
\]
is preserved. Indeed, tensoring with the full cut scales the two
individual lengths and the slot length by \(|F|\), and the new
intersection contains the old intersection tensored with that cut.
The two packet inclusions and the mixed square of
marks are preserved by functoriality. Thus every intermediate term
is again a marked pair with the original bounds.

For \(K\subseteq J\) and any enumeration \(v\) of \(J\setminus K\)
without repetitions, the first row at every fixed \(B\) on \(S_2(I)\)
satisfies
\begin{equation}\label{trial:stage}
 X_l^{K,I}(\,\cdot\,,B)
 \simeq_{\rm row}
 \mathcal F_{v,\sigma} X_l^{J,I}(\,\cdot\,,B).
\end{equation}
Indeed, deleting successive indices leaves exactly \(S_1(K)\), and
appending \(v\) to \([l]\setminus J\) gives a permutation of
\([l]\setminus K\). The second block contributes its ordered product
between the two lists. It can be moved across the new steps by row
isomorphisms. For two arbitrary neutral factors \(F,G\), give them
distinct colors, commute the colored products, and use the inverse
entrance maps. Applying this to one factor at a time and then using
Lemma~\ref{trial:order} proves \eqref{trial:stage}. The second row has
the corresponding comparison with the first width fixed.

There is a separate comparison when the two \emph{blocks} exchange
order. Keep the selected widths and color the entire selected factor
\(F_r\) by its own vertical axis. The two blocks use disjoint trial
supports. A step on one side and a step on the other now commute as
marked pairs. Indeed, they shift distinct arguments, and the products
on objects, identities on marks and full cuts on packets agree in the
two orders. Induction first on one list and then on the other gives
the same colored pair in both orders. Each of the two original pairs
has row comparisons to this pair in both directions of evaluation.
Here the colored reference for the original widths uses the \(Q_r\),
whereas the reference in Lemma~\ref{trial:order} uses the \(Q_r^1\).

\subsection{Passage to the limit}
We call the base evaluation and the evaluations obtained by increasing
one trial width by \(a_r/50\) the \emph{faces} of a stage. Its
\emph{window} consists of the objects at these faces, the maps from
the base to the raised faces and the point packets at the base, with
the opposite face held fixed. The permanent trials of \cite[\S9]{A}
use these windows for the phase measurements.

\begin{theorem}[Simultaneous finite recovery]\label{thm:trials}
For the marked pairs of Proposition~\ref{prop:marked} there is a
single bounded limit construction and a pair of windows for the
permanent trials with the following properties. For every choice of the integer
presentations in \eqref{trial:direct} on the two sides, the construction
gives marked pairs \(X^{J,I}\) for all finite \(J,I\).
\begin{enumerate}
\item For fixed \(I,B\) and any endpoint \(K\), the first rows
obtained from all \(J\supseteq K\) by freezing \(J\setminus K\) in
any order, with any unit substitutions, admit comparisons
\eqref{trial:row} satisfying \eqref{trial:triangle}. They include
the row of \(X^{K,I}\) itself. The symmetric assertion holds in the
second direction.
\item The two orders of the blocks have an identical colored
reference at every stage and in the limit. In each direction at a
fixed opposite width the two orders and the reference admit coherent
row comparisons in the limit.
\item At \(J=I=\varnothing\) and the two identity widths the rows
give the same object of rank one. At all active faces the limit
retains the objects, marks and packet cuts of the given windows
with the ordered actions in \eqref{trial:ordered}. Freezing commutes
up to row comparison with the common scaling used for the permanent
trials.
\end{enumerate}
\end{theorem}

\begin{proof}
Fix a free ultrafilter on \(\mathbb N\). To evaluate the sequence for
\(J,I\) at index \(l\) use stage
\[
 t(l)=\max\bigl(\{l\}\cup\{r+1:r\in J\cup I\}\bigr).
\]
This choice is symmetric, covers both sets even at the initial indices
and agrees with \(l\) eventually. Every fixed row has the same
multiplier at all these stages. We use bounded passage to the limit
in the fixed extension, as in \cite[Theorem~6.6]{A}, together with the
simultaneous transfer of neutral actions in \cite{LeanPair}.
We describe explicitly the uniformity required of this passage.

For every possible presentation choose the summand in
\eqref{trial:direct}. Include among the fixed arrows the identities
of the permanent factors on both sides and
\[
 \bigcup_{i=1,2}\ \bigcup_{r\geq 0}
 \left\{1_{Q_{i,r}(m,n)}:m,n>0,\ n a_{i,r}=m\right\}.
\]
Here \(Q_{i,r}(m,n)\) uses the chosen summand for that presentation.
This set is countable. A single return from the common ultrapower to
the ambient system fixes these arrows.
Denote the resulting operation by \(L\). It transports the two
markings and their packet cuts with the same bounds. Exactness of the
stage marking laws gives zero error for every fixed pencil and packet
test. The mixed squares and the two packet inclusions hold at each
stage, so their limiting versions hold as well. Set
\(X^{J,I}=L((X_{t(l)}^{J,I})_l)\).

Two facts about \(L\) are useful here. First, an eventual row
comparison passes to a row comparison. Choose the maps on the
ultrafilter-large set where they exist. Their kernels and cokernels
vanish there, so they induce isomorphisms in the ultraproduct.
Composition transmits the marking identities. Passage of rectangles
gives packet inclusions, which are equalities by the surjective fan
argument in the proof of Lemma~\ref{trial:one}. Second, for a fixed
factor \(Q\) whose identity was included, the comparison
\[
 L\bigl((Z_l[y,d]\star Q)_l\bigr)
 \simeq_{\rm row} (L((Z_l)_l))[y,d]\star Q
\]
is given at \(A\) by the neutral action comparison on the sequence
\((Z_l(A+d e_y))_l\). Naturality gives the marking square, and the
image of the packet is the transported cut times the full cut of
\(Q\). Before the right action the multiplier has only acquired the
fixed factor \(d\), so both sequences are controlled.

Apply these two facts to \eqref{trial:stage}, first with all widths
original. The first transfers the eventual comparisons and the second
moves the finitely many specified factors through \(L\), one at a
time. Now Lemma~\ref{trial:order} allows arbitrary unit substitutions
in the limit. For each fixed endpoint choose maps to its actual row
and use \(u_\beta^{-1}u_\alpha\) as before. This permits even the
empty list and requires no common tail over infinitely many choices
of \(J\). The same argument applies in the other direction. The
colored pairs agree at each \(t(l)\), hence under \(L\). The two
uncolored orders compare to that third vertex by the first fact,
giving the claimed squares. The choices of maps are made separately
for each fixed opposite width \cite[\leanid{M9PairCoherent}]{LeanPair}.
At empty trial sets the initial
supports remain, and both identity determinants are \(1\).

To identify the actual evaluations, put
\[
 A_J=1_{S_1}+\sum_{r\in J}a_{1,r} e_{y_{1,r}},
 \qquad A_J^{i}=A_J+(a_{1,i}/50)e_{y_{1,i}}\quad(i\in J)
\]
and use \(A_J^*=A_J\). Define \(B_I^j\) similarly. Write \(F_l\) for
the product of the frozen \(Q\)'s on side one followed by those on
side two, all at stage \(t(l)\). Let \(W_l^{ij},s_l^{ij},P_l^{ij}\)
denote the original, unscaled first window there, with opposite
face \(j\in I\cup\{*\}\). For \(i\in J\) the three evaluations are
\begin{equation}\label{trial:values}
 \begin{aligned}
 X^{J,I}(A_J^i,B_I^j)&=L_{\rm ob}\bigl((W_l^{ij}\star F_l)_l\bigr),\\
 s^{ij}&=L_{\rm ar}\bigl((s_l^{ij}\star 1_{F_l})_l\bigr),\\
 P^{ij}&=L_{\rm cut}\bigl((W_l^{*j}\star F_l)_l,\,
                   (P_l^{ij}\otimes\mathbf 1_{\eta F_l})_l\bigr).
 \end{aligned}
\end{equation}
Here \(\eta\) denotes the generic fiber, \(\mathbf 1_{\eta F_l}\)
its full cut, and \(L_{\rm cut}\) takes both the ambient objects and
the cuts as arguments. The object formula also holds for \(i=*\).
Adding the frozen widths to the active ones restores the exact stage
widths, including any indicated rise. Thus \eqref{trial:ordered}
gives all three identities before passage to \(L\). The active
indices ensure admissibility of both packet sequences. Evaluation
in the other direction uses the same \(F_l\) in the same order.

It remains to relate this calculation to the permanent trials.
At stage \(l\) consider all faces introduced by that stage on either
side. At the moment of introduction their multipliers are
\[
 \prod_{r<j}a_r \quad (j\le l),\qquad
 (a_j+a_j/50)\prod_{r<j}a_r\quad (j<l)
\]
for the base and the raised faces, respectively. Choose a positive
integer \(d_l\) which is a positive integral multiple of every such
number \(c\) on both sides. The product of their numerators suffices.
Choose a common neutral \(Y_l\) with \(d_l|Y_l|=1\). The permanent
construction replaces each row \(Z\) by \(Z^{\oplus d_l}\star Y_l\).

To see why this suffices, fix the opposite face of multiplier \(c\)
and let \(T\) be the ordered product of its subsequent permanent
factors through stage \(l\). Its current row multiplier \(b\)
satisfies \(b|T|=c\), since each subsequent width is paired with a
factor of reciprocal rank. Write \(ec=d_l\) with \(e\) a positive
integer. Then \(Z^{\oplus e}\star Y_l\star T\) has multiplier one.
On a reserved initial axis \(y\), \eqref{trial:split} gives
\[
 (Z^{\oplus e}\star Y_l\star T)[y,c]
 \simeq_{\rm row}
 (Z^{\oplus d_l}\star Y_l\star T)[y,1].
\]
Transporting the representatives by this isomorphism realizes the
scaled window with its tail factor, including all its packets and
marks. The same \(d_l,Y_l\) work in the other direction.
Moreover, for every permitted list,
\begin{equation}\label{trial:scale}
 \mathcal F_{v,\sigma}(Z^{\oplus d_l}\star Y_l)
 \simeq_{\rm row}
 (\mathcal F_{v,\sigma}Z)^{\oplus d_l}\star Y_l .
\end{equation}
Use the additive comparison to move the copies onto \(Y_l\),
move this single factor past the list by the two-color argument,
and apply the inverse additive comparison. This proves the assertion
on the actual scaled rows. Restricting the fixed arrows to those
of the permanent trials leaves \(L\) and its bounds unchanged.
Consequently both scaled windows, their mixed squares and
\eqref{trial:values} use the same stage markings and the same
limit construction \cite[\leanid{Manuscript.recovery}]{LeanPair}.
\end{proof}

The comparison \eqref{trial:scale} concerns whole rows. It requires
neither cancellation of a neutral factor nor an identification of an
individual permanent factor with \(Q_r\) by rank. In particular, when
the two permanent windows are used to form the joint system below,
the finite comparisons are retained for those very windows.
This is the additional information recorded by
\(\mathtt{WithTrials}\) in \cite{LeanPair}. Its construction uses only
ellipticity of \(E_1,E_2\) and includes \(E_1=E_2\).

\section{Simultaneous phase measurements}\label{sec:readings}

Chen \cite[Prop.~6.1]{Chen1} constructs simultaneous phase
projections and transports them across a prime power. We give
the two-curve construction on the windows of
Theorem~\ref{thm:trials}, keeping track of the common local
evaluation. Up to this point no distribution theorem for Frobenius
traces has been used. In this section $G=\mathrm{SU}(2)^2$, each
factor being identified with the unit quaternions. On
$Z=\mathbb R\times G$ we use addition in the first coordinate and
multiplication in the second. Write
\[
 B=(a,a+\ell)\times G\times(0,H),\qquad
 0<\ell\le0.54,\quad H>0,\qquad v(B)=\ell H .
\]
A slot is the target of evaluation in this box. Its normalized rank
is $v(B)$. The depth coordinate is a filtration. On restricting a
box of depth $H$ to depth $u<H$ on the same band, the part above
$u$ is the kernel of truncation. We work on these subquotients and
never require a splitting.

\subsection{Commuting projections}
Take the two families at the identity widths in
Theorem~\ref{thm:trials}. Apply the one-curve measurement construction
of \cite[\S9]{A} to each of the two permanent windows on that family.
On a fixed slot subquotient it gives two resolutions $P_i$, indexed
by Borel sets of $\mathbb R\times\mathrm{SU}(2)$. Time events have
the same projection on both sides. For each resolution the projection
of an intersection is the composite and complementary events act by
complementary idempotents.

The passage to two resolutions uses both faces of a trial.
The one-coordinate construction approximates the image of a
projection and the image of its complement by packet cuts in the
rank metric. The cuts representing one coordinate must remain stable
under the other coordinate. To check this, start with the opposite
point packets in Proposition~\ref{prop:marked}. On raising a trial
coordinate the square \eqref{common:square} transports their
inclusions to the next face. Taking their images and inverse images
through the row comparisons of Theorem~\ref{thm:trials} preserves
these inclusions. The same reasoning applies to the complementary
test. Thus the two approximations take place in a single family of
stable cuts. This is the simultaneous form of the point-packet
argument in \cite[\leanid{PacedValuedMotion},
\leanid{PacedPriceRFGlobal}]{LeanPair}.

\begin{lemma}\label{lem:resolution}
Let $P_1,P_2$ be the resolutions above, either on a generic slot
or at a fixed local evaluation. They determine a resolution $P$ on
$Z$. If $\pi_i(t,g)=(t,g_i)$, then for Borel events $U,V$ one has
\begin{align}
 P(\pi_1^{-1}U\cap\pi_2^{-1}V)&=P_1(U)P_2(V),\label{eq:rect}\\
 |\operatorname{im}P(\pi_1^{-1}U\cap\pi_2^{-1}V)|
 &=|\operatorname{im}P_1(U)\cap\operatorname{im}P_2(V)|.\notag
\end{align}
Here the bars denote rank on a generic slot and length on a local
one. Restriction and truncation intertwine the joint projections.
\end{lemma}
\begin{proof}
Write $P_1(U)=e$, $P_2(V)=f$. Stability under $e$ is closed in
the rank metric. Indeed the defect of the inclusion $eX\subset X$
is bounded by twice the rank distance from $X$ to an $e$-stable
cut, by intersecting the two cuts and using that images cannot
increase rank. Apply this to $\operatorname{im} f$ and $\ker f$
separately. Since $f$ is idempotent, preservation of these two
summands yields $ef=fe$. The claimed image identity now holds
algebraically.

For finitely many events form all products that take each idempotent
or its complement once. These are mutually orthogonal and sum to the
identity. The lengths of their images give consistent weights on
the finite Boolean algebras, since adding an event splits each old
image into two summands. The two marginal laws are already countably
additive. One can recover the joint law by coding each standard
Borel coordinate with a countable separating algebra. The consistent
cylinder weights give a finite measure on the two code spaces.
Both coordinate codes are almost surely in the images of the
original spaces, by the marginal identities. Pulling the coordinates
back gives the coupling of
\cite[\leanid{SingleReadout.joint\_law}]{LeanPair}.
The agreement of the time projections puts this measure on the
common-time diagonal, as seen by testing a countable basis of
intervals.

On the rectangle algebra the rank distance of two projections,
measured by the rank of their difference, is the measure of the
symmetric difference. Indeed the joint finite partition diagonalizes
both projections with entries zero or one. Approximate a Borel set
in this finite measure by algebra sets. Rank completeness gives a
unique projection in the limit, independent of the approximants.
The Boolean identities pass to the limit. So do the intertwining
identities, first checked on rectangles. This construction also
recovers both marginal projections as endomorphisms on the original
slot \cite[\leanid{SharedProjection.rectangle}]{LeanPair}.
\end{proof}

By restriction the rank measures agree on subbands. The depth exact
sequence subtracts the measures at two depths, so the compatible
finite measures define a locally finite Borel measure $\lambda_*$
on $Z\times\mathbb R$ giving no mass to $u\le0$.
Its time-depth marginal is $dt\,du$ for positive depth. For example,
the rank assigned by the layer above $u_0$ to an event $A\subset Z$
is
\[
 \lambda_*\{(z,u)\in B:z\in A,\ u_0<u<H\}.
\]
We identify its phase law in Section~\ref{sec:inequality}.
In particular, no product law for the phases has been used to
construct $P$.

\subsection{The local sample and the crossing map}
For a fixed $p\in\mathcal P$ take one local evaluation on the
common arithmetic object. Record both quaternion measurements and
the lengths needed for all named restrictions, profiles and
intersections. Use the image of this map as the sample space
$\Omega_p$, with the pushforward probability. Each sample $\omega$
has a representative in the original evaluation space. The choice
of representatives need not be measurable. Each recorded coordinate
is measurable by the forward construction and has the same value
at every representative of that sample
\cite[\leanid{PacedTraceLaw}, \leanid{PacedTraceOnSamples}]{LeanPair}.

The resulting $h_p(\omega)=(h_{1,p}(\omega),h_{2,p}(\omega))$ satisfies
the pointwise identities
\begin{equation}\label{eq:phases}
 2\sqrt p\,\operatorname{Re}h_{i,p}(\omega)=a_{i,p}
 \qquad(i=1,2,\ \omega\in\Omega_p).
\end{equation}
In fact the two single-coordinate measurements of the actual place
have these traces by the division-tower identification.
Both measurements are entries of the same record, so passage to
a representative preserves the two equalities at once. This last
step is distinct from the almost-everywhere calibration of the
individual Borel tests.

Write $\alpha_p=(L_p,h_p(\omega))$. For an integer $j$, let
$B'$ have left endpoint $a'=a+jL_p$, length $\ell$ and depth $H'<H$.
At duration $D$ the crossing is allowed if
\begin{equation}\label{eq:allowed}
           0<D\le L_p\min(e^a,e^{a'})(H-H').
\end{equation}
The whole-slot crossing of \cite[Lemma~6.5]{A} is a surjection
$F:S_B\to S_{B'}$ satisfying $F\,\operatorname{ev}_B=\operatorname{ev}_{B'}$
on the specialized source. At either sign of $j$ use the corresponding
one-coordinate transport, on the selected representative above.
The two transports concern this same map $F$. With
$\tau(z)=z\alpha_p^j=(t+jL_p,gh_p(\omega)^j)$ we obtain
\begin{equation}\label{eq:cross}
                 F P_B(\tau^{-1}A)=P_{B'}(A)F .
\end{equation}
Indeed use \eqref{eq:rect} and move $F$ through the two factors one
at a time. The intertwining class is closed under complements and
increasing unions, by continuity in length. The rectangle identity
therefore suffices. In particular no invariance of $\lambda_*$ under
$\tau$ is presumed. On each specialized layer the image length is
$D$ times the generic rank of the event. The same representative
gives \eqref{eq:phases} and \eqref{eq:cross} at every allowed width
and duration \cite[\leanid{Readout.traces}, \leanid{Readout.crossing}]{LeanPair}.

\subsection{The common cost}
For an event in $B$ take the degree of the saturated quotient at
width $v(B)$ divided by $v(B)$ when its kernel is rational, and
assign $+\infty$ otherwise. Denote this cost by $c_B$. The lattice
inequality for degrees gives submodularity. Closedness of the
bounded-degree cuts in the rank metric gives lower semicontinuity
for convergence in measure. For fixed $v\in\mathbb H$, where
$\mathbb H$ denotes the real quaternions, either coordinate obeys
\begin{equation}\label{eq:singlecost}
 \int_b^c c_B\bigl\{(t,g,u)\in B:
       \langle v,g_i\rangle-u/H>s\bigr\}\,ds
       \ll_{v,b,c,\ell}e^a H\qquad(b\le c).
\end{equation}
To see that the two bounds use one cost, take the two windows at
their common identity face. Apply the single-coordinate bound of
\cite[(9.35)]{A} to each. Calibration identifies the projected
coordinate with the single-coordinate measurement almost everywhere
on that layer. The identity of the underlying slot in
\eqref{trial:values} transports the second quotient degree to the
first slot. Formula \eqref{trial:scale} ensures that the same
identification works with the scales used for the permanent trials
\cite[\leanid{RFPrice.Panels.concrete\_integral}]{LeanPair}.
Exceptional thresholds of positive level mass form a countable
set. Off it, convergence of thresholds gives convergence in measure,
which also verifies measurability of the integrand in
\eqref{eq:singlecost}.

\subsection{Four compatibility properties}
We describe the additional information on the joint system that
will be used to pass from local measurements to global inequalities.
A profile $Q$ specifies a depth $Q(t,g)$, and its mask keeps the
strict subgraph of $Q$. A profile fits in $B$ if it is at most $H$
and vanishes off the time band of $B$.

\begin{proposition}\label{prop:four}
The joint projections and evaluations just constructed have the
following properties on the same family.
\begin{enumerate}
\item At capacity, finite cost of a fitting profile is equivalent to
rationality of its mask kernel. Rationality is preserved under
generic inverse images and images at all nonnegative widths.
\item A single auxiliary prime $q$ works for changes of width in
all boxes. If a saturated subobject of rank $r$ in a regular slot
quotient is transported from width $v$ to $w\ge v$, its degree
increases by at most
\begin{equation}\label{eq:width}
                r e^{a+\ell}(w-v+H\log q).
\end{equation}
\item The initial inclusion and final projection of local intervals
are exact on the reductions of cuts. Initial inclusions commute with
the actual evaluations of every profile.
\item For a pair of disjoint equal-length bands, with regular
profiles supported in the respective bands, one can compare all
overlap cells by characters on a common thick slot. For fixed prime,
positive power, sample, width, positive duration and upper depth bound,
the slot and its maps can be chosen before the cells and subdivisions.
\end{enumerate}
\end{proposition}

\begin{proof}
For (1) identify the generic targets at different widths by their
changes of width. At capacity the evaluation of a whole box has
full rank. The image of the inverse image of a cut in a full target
is the cut itself. The saturated representatives of integral maps
give the asserted preservation under inverse image and image.
Together with the definition of $c_B$ this also explains the
single-box criterion for regularity. Pull back the rational mask
at capacity to obtain rational source kernels at every width.
Restricting or truncating and taking the image at full capacity
recovers rational masks in every containing box. For other boxes
first intersect with the smaller time band and truncate the depth.
These are the operations of the rational presentations in
\cite[\leanid{GenericFacts.presentation}, \leanid{SlotComparison}]{LeanPair}.

For (2) fix a prime in the common good set before choosing the box.
The change of width in the restriction family preserves ranks.
By the endpoint formula for its reduction
\cite[(6.1)]{A}, \cite[\leanid{LocalRadix.sharp}]{LeanPair}, the
degree difference on a saturated subobject is the length of the
kernel of its reduced map at duration
$e^{a+\ell}(w-v+H\log q)$. The source has length $r$ times this
duration. This proves \eqref{eq:width}. To bound a restricted
image, transport it back to capacity. The complementary quotient
there has nonnegative degree. Indeed the full source has degree
zero, the inverse image of the subobject has nonpositive degree by
semistability, and the torsion defect of the map to the complementary
quotient is nonnegative. Hence at capacity the subobject has degree
at most that of the entire quotient. This is the comparison needed
for distant bands.

For (3) write $V_D$ for the local source at duration $D$. The
interval exact sequence for $0\le s\le D$ is
\[
 0\longrightarrow V_s\xrightarrow{\ \iota\ }V_D
      \xrightarrow{\ \pi\ }V_{D-s}\longrightarrow0 .
\]
The saturated representative of each cut restricts to this sequence
with the same exactness. On a whole box the evaluation squares
commute with $\iota$. They continue to commute after projection on
a Borel set, finite subdivision, and passage to the rank limit on
a depth subquotient. This gives the squares for the actual profile
kernels \cite[\leanid{PacedTraceOnExact}]{LeanPair}.
The reduced generic kernel is contained in the actual kernel.
The possible difference is retained in the calculation of loss.

For (4) enlarge the depth to cover the prescribed bound and all the
required crossings using \eqref{eq:allowed}. For fixed endpoints
the subdivision maps agree because restriction and successive
crossings commute on refinements. Thus a single system of maps
works on every cell. In the dual description a quotient with kernel
$K$ gives the annihilator
\[
               K^\perp=\{\chi:V\longrightarrow\mathbb R/\mathbb Z
                              \mid \chi(K)=0\}
\]
in the group of additive characters of the common source $V$.
Extension of characters to the larger group follows from divisibility
of $\mathbb R/\mathbb Z$. Taking annihilators reverses inclusion,
exchanges the relevant meets and joins, and gives the character
subgroup the length of the quotient. Applying this operation to
(3) and \eqref{eq:cross} supplies the rectangle lengths and shear
identities for the overlap calculation
\cite[\leanid{Wide.primal}, \leanid{Diagram.fibre}]{LeanPair}.
The resulting inequalities are detailed in the proof of
Proposition~\ref{prop:two-band}.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:A}]
Proposition~\ref{prop:marked} constructs the simultaneous markings.
Take the bounded limit and the windows in Theorem~\ref{thm:trials}.
Use these windows in Lemma~\ref{lem:resolution}, and at each place
take the record with the two readings \eqref{eq:phases}. Equation
\eqref{eq:cross} and Proposition~\ref{prop:four} supply the joint
transport and geometric properties. More precisely, the system
is the one obtained from the common axis of these windows and its
two priced measurements. The finite comparisons survive because
the limiting construction was chosen to include all the required
fixed arrows before the two integer presentations were quantified.
Forgetting them recovers the same system
\cite[\leanid{joint\_with\_trials}, \leanid{WithTrials.linked}]{LeanPair}.
\end{proof}

\section{From Frobenius traces to the joint phase law}\label{sec:inequality}

Fix the joint system for \(E_1,E_2\) and assume the joint
Sato--Tate input.  Write \(dg\) for Haar probability on
\(G=\mathrm{SU}(2)^2\) and put \(d\kappa=dt\,dg\) on
\(Z=\mathbb R\times G\).  There are two measures to identify.
One comes from the local phases \(h_p\), the other from the ranks
of the joint projections.  The trace distribution determines only
the image of the first measure under
\[
  \pi(g)=(\operatorname{Re}g_1,\operatorname{Re}g_2).
\]
We first use the geometry to obtain translation invariance.  The trace
distribution then determines all polynomial moments.

\subsection{Profiles and their kernels}
A profile is a bounded nonnegative Borel function \(P\) on \(Z\)
vanishing outside a bounded time interval.  Write \(R(t,g)=e^t\)
and \(A_P=\{(z,u)\mid 0\le u<P(z)\}\).  We use the masses
\[
 \begin{aligned}
  m_*(P)&=\lambda_*(A_P),&
  M_*(P)&=\int_{A_P}R(z)\,d\lambda_*,\\
  \mu(P)&=\int_Z P\,d\kappa,&
  \nu(P)&=\int_Z RP\,d\kappa .
 \end{aligned}
\]
The joint measure satisfies \(\lambda_*\{u\le0\}=0\).  Let \(K_w(P)\)
be the cut of the neutral object \(T(w)\) on which evaluation on
\(A_P\) vanishes.  The rank, denoted by vertical bars, satisfies
\begin{equation}\label{ineq:kern}
 \begin{aligned}
  K_w(P\vee Q)&=K_w(P)\cap K_w(Q),\\
  w-|K_w(P)|&\le m_*(P),\\
  \Delta(K_w(P),K_w(Q))&\le \lambda_*(A_P\mathbin{\triangle}A_Q).
 \end{aligned}
\end{equation}
Here \(P\vee Q\) is the pointwise maximum and
\(\Delta(X,Y)=|X|+|Y|-2|X\cap Y|\).
Regularity means that the extended cost of \(A_P\) is finite in every
box.  For a profile contained in a single box it suffices to check that
box, by rationality of the masked kernel and its compatibility with
restriction \cite[\texttt{SlotComparison}]{LeanPair}.
A regular profile has rational \(K_w(P)\).  Its slot
quotient has degree
\begin{equation}\label{ineq:degree}
  q_w(P)=wM_*(P)+\xi(P).
\end{equation}
For a box \(B\) of length \(\ell\), depth \(H\), and capacity
\(v=\ell H\) containing the profile, \(q_v(P)=v\,c_B(A_P)\), where
\(c_B\) is the normalized dual cost.

At a fixed \(p,\omega\) and duration \(D\), write
\(\bar X\) for the reduction of a cut,
\(S_p(Q;D)\) for the actual kernel of evaluation and
\(\operatorname{len}\) for length.  In particular,
\(\overline{K_w(Q)}\subseteq S_p(Q;D)\).
The loss of a restricted evaluation and the excess of intersection are
\begin{align*}
 \mathcal L_D(X,Q)&=\operatorname{len}(\bar X\cap S_p(Q;D))
                       -D|X\cap K_w(Q)|,\\
 \mathcal E_D(X,Y)&=\operatorname{len}(\bar X\cap\bar Y)-D|X\cap Y|.
\end{align*}
For rational \(X,Y\), regular \(Q\), any finite set of primes in
\(\mathcal P\), and one fixed duration \(D_p\ge0\) per prime,
the degree inequalities of \cite[(5.7), (5.8)]{A} take the form
\begin{equation}\label{ineq:account}
\begin{aligned}
 \sum_p\mathbb E_p\mathcal L_{D_p}(X,Q)
 &\le \deg(X\cap K_w(Q))+i_w(X,Q)-\deg X,\\
 \sum_p\mathbb E_p\mathcal E_{D_p}(X,Y)
 &\le \deg(X\cap Y)-\deg X-\deg Y .
\end{aligned}
\end{equation}
The symbol \(i_w\) denotes the degree of the saturated image.
It equals \(q_w(Q)\) for \(X=T(w)\) when the generic codimension
is \(m_*(Q)\).  The loss is nondecreasing in \(D\) on the same sample.
Indeed, the initial interval embeds with its length unchanged and
the reduced generic kernel pulls back exactly.  The evaluation square
maps the shorter actual kernel into the longer one.  Thus the quotient
whose length is the shorter loss injects into the corresponding
quotient for the longer interval.  This permits a sample-dependent
lower estimate for the loss inside a fixed duration in
\eqref{ineq:account}.

\subsection{Vanishing in distant bands}
For compact \(F\subset U\subset G\) with \(U\) open, let
\(I=(a,a+\ell)\), \(0<\ell\le0.54\).  For every \(H>0\) there is
a regular \(Q\) such that
\begin{equation}\label{ineq:sep}
 H\mathbf 1_{I\times F}\le Q\le H\mathbf 1_{I\times U},
 \qquad q_{\ell H}(Q)\ll_{F,U,\ell}e^aH^2 .
\end{equation}
To see this, identify each factor with the unit quaternions.  For a
ball of radius \(r\) about \(q\) take \(k=8/r^2\).  The linear form
\(\langle kq,y\rangle=k-k\|q-y\|^2/2\) is at least \(k-1\)
on the half ball and at most \(k-4\) outside the ball.  Clip
\(\langle kq,y\rangle-s\) to \([0,1]\), multiply by
\(H\mathbf 1_I\), and average the cost over \(k-3\le s\le k-2\).
Inside the box the strict subgraph is the level set
\(\langle kq,y\rangle-u/H>s\).  The single-coordinate estimate
gives a choice with
\(c_B\ll e^a H\).  Take minima for the two factors and maxima for
a finite covering of \(F\) by the smaller product neighborhoods.
Submodularity bounds the resulting cost by the sum of the chosen
costs.  This proves \eqref{ineq:sep} with a constant independent of
both position and depth.

For continuous \(P\), put \(\rho_p=L_p/p\) and define
\[
 D_P(Y,g)=\sum_{p\in\mathcal P}\rho_p\,
       \mathbb E_p P(Y-L_p,g h_p^{-1}).
\]

\begin{lemma}\label{ineq:far}
Fix a continuous profile \(P\), \(w,\epsilon>0\) and \(g\in G\).
There are \(\ell>0\) and
a neighborhood \(U\) of \(g\) with the following property.  For
each \(\delta>0\) there exist \(H_0>0\) and \(C\) such that if
\(D_P(Y,g)>w+\epsilon\), \(0<H\le H_0\), and
\(0\le T\le H\mathbf 1_{(Y,Y+\ell)\times U}\), then
\begin{equation}\label{ineq:farbound}
  |K_w(P)|-|K_w(P\vee T)|\le\delta H+C e^{-Y}.
\end{equation}
\end{lemma}

\begin{proof}
If \(P\) vanishes for \(|t|>B_0\), Chebyshev's estimate gives
\[
 \sum_{|L_p-Y|\le B_0}\rho_p
 \le e^{B_0-Y}\sum_{p\le e^{Y+B_0}}L_p
 \le C_0
\]
with \(C_0\) independent of \(Y\).  Choose \(\eta>0\)
with \(3C_0\eta\le\epsilon/2\).  Use \eqref{ineq:sep} on finitely
many neighborhoods where \(P\) varies by less than \(\eta\), taking
the maximum of the resulting minorants.  This gives a regular
\(A\le P\le A+\eta\).  Write \(X=K_w(A)\).
Choose a small ball about \(g\) and a short length \(\ell\) so
that throughout these neighborhoods, also after a common right
translation in the phase, the variation of \(P\) is at most \(\eta\).
Require \(e^\ell w<w+\epsilon/4\).  In the band starting at \(Y\),
take \(Q\) from \eqref{ineq:sep} for this ball and its concentric
half ball \(U\).  Put \(r=|X|-|X\cap K_w(Q)|\).  Modular rank
and \(T\le Q\) bound the left side of \eqref{ineq:farbound} by \(r\).

For \(H\le\eta\), the crossing at \(p,\omega\) gives full loss \(sr\)
at duration
\[
 s=e^Y\rho_p\big(P(Y-L_p,g h_p^{-1})-3\eta\big)_+ .
\]
Indeed, on the inverse translate of the set where \(Q>0\), the depth
in \(A\) is at least \(H+s/(L_p e^{Y-L_p})\) when \(s>0\).
Thus \(S_p(A;s)\subseteq S_p(Q;s)\) and the reduction of \(X\)
lies in \(S_p(Q;s)\).
Increase the duration to \(D_p=e^Y\rho_p\|P\|_\infty\) and use
\eqref{ineq:account} and \(\deg(X\cap K_w(Q))\le0\).  Thus
\[
  e^Y(w+\epsilon/2)r\le i_w(X,Q)-\deg X .
\]
In the other direction, transport the saturated image to capacity
\(v=\ell H\le w\).  Its complementary quotient there has nonnegative
degree by semistability and full evaluation of the entire box.
In changing width back
to \(w\), the increase in degree is a reduction kernel length bounded
by ambient length, at duration \(e^{Y+\ell}(w-v+H\log q)\)
for the fixed auxiliary prime \(q\)
\cite[\texttt{JointGeometry.comparison}]{LeanPair}.  Consequently
\[
 i_w(X,Q)\le C_1e^Y H^2+e^{Y+\ell}(w+H\log q)r .
\]
Choose \(H_0\) so that \(e^\ell(w+H\log q)\le w+\epsilon/4\).
The two estimates give
\(r\le4(C_1H^2-e^{-Y}\deg X)/\epsilon\), which proves the
claim on further decreasing \(H_0\).
\end{proof}

\subsection{Propagation and Haar measure}
The input from \cite[Theorem~2.1(2)]{T}, after partial summation
and finite excision, gives for every continuous \(\psi\) on the
trace square and \(l>0\), as \(Y\to\infty\),
\begin{equation}\label{ineq:trace}
 \sum_{Y<L_p\le Y+l}\rho_p\,\mathbb E_p\psi(\pi(h_p))
    \longrightarrow l\int_G\psi(\pi(g))\,dg .
\end{equation}
All prime sums in this section are restricted to \(\mathcal P\).
By compactness the measures
\(T^{-1}\sum_{L_p\le T}\rho_p\,\operatorname{law}(h_p)\)
have a weak limit \(\sigma\) along some sequence \(T\to\infty\).
Averaging \eqref{ineq:trace} over consecutive unit intervals shows
that \(\sigma\) is a probability measure with the same trace image
as \(dg\).
Put \(S=\operatorname{supp}\sigma\),
\(\mathcal H=\overline{\langle S\rangle}\), and
\(O(P,w)=\{g\mid\limsup_{Y\to\infty}D_P(Y,g)>w\}\).
For continuous \(P\), integration along this sequence gives
\begin{equation}\label{ineq:mean}
 \frac1T\int_0^T D_P(Y,g)\,dY
  \longrightarrow \int_G\int_{\mathbb R}
             P(t,gs^{-1})\,dt\,d\sigma(s).
\end{equation}
The end intervals contribute \(O_P(1/T)\) by the bounded window
mass used in Lemma~\ref{ineq:far}.

\begin{lemma}\label{ineq:propagation}
If \(P\) is continuous, \(w>0\), and \(O(P,w)\mathcal H=G\),
then \(K_w(P)=0\) and \(w\le\mu(P)\).
\end{lemma}

\begin{proof}
Say that a point is reachable if some fixed neighborhood lies in
\(O(Q,w)\) for a continuous \(Q\ge P\) with arbitrarily small
loss \(|K_w(P)|-|K_w(Q)|\).  This is an open condition.  Finite
families of enlargements can be combined by a maximum, since the
loss for an intersection is bounded by the sum of the losses on the
original cut.

At \(x\in O(P,w)\) choose a fixed excess \(\epsilon>0\) attained
arbitrarily far out.  Use the neighborhood in Lemma~\ref{ineq:far}
to take a continuous cutoff \(q\) supported there and equal to one
near \(x\).  In disjoint qualifying bands put continuous bumps
\(\phi_i(t)q(g)\), of height at most \(H\), with \(\phi_i=H\) on
the middle half of its band.  Given \(A>0\), take \(N\) large and
\(H=4A/(N\ell)\).  The sum \(\phi=\sum_i\phi_i\) has integral
at least \(A\), while the loss on adjoining the bumps is bounded by
\[
    4A\delta/\ell+C\sum_i e^{-Y_i}.
\]
Choose \(\delta\) first, then \(N\), then the positions \(Y_i\).
The bound can be made arbitrarily small.

For \(s\in S\) and \(y\) near \(xs\), the function \(q(yh^{-1})\)
equals one for \(h\) in a fixed neighborhood of \(s\) of positive
\(\sigma\)-mass.  Taking \(A\) large in \eqref{ineq:mean} puts that
neighborhood of \(xs\) in the excess set of the enlargement.
At \(s=1\) a stronger assertion holds.  Since
\(\pi^{-1}(\pi(1))=\{1\}\), compactness gives a neighborhood of
\(\pi(1)\) whose inverse image lies in any prescribed neighborhood
of \(1\).  A continuous cutoff \(\psi\) in that neighborhood gives
\(0\le\psi(\pi(h))\le q(yh^{-1})\) uniformly for \(y\) near \(x\),
with \(\int_G\psi\circ\pi\,dg>0\).  Apply \eqref{ineq:trace} on the
middle half of each band, translated to the prime variable.  For
large enough \(A\) the drift of the enlargement exceeds \(w+1\)
throughout that neighborhood for all sufficiently large \(Y\).

Thus every point of \(O(P,w)\) is reachable.  Reachability is stable
under right multiplication by \(S\).  Indeed, fix a closed
neighborhood inside the reachable neighborhood.  Enlarge the
profile to place this closed set in excess.  Its translate by
\(s\in S\) is compact, so the argument at \(xs\) applies on a finite
cover of the translate.  The two enlargements can each use half the
allowed loss.  Positive words in \(S\) are dense in
\(\mathcal H\) by compactness.  If \(y=xk\) with \(x\in O(P,w)\)
and \(k\in\mathcal H\), choose such a word \(v\) close enough to
\(k\) that \(yv^{-1}\) is reachable.  Hence \(y\) is reachable.

Two finite coverings now suffice, first to put all of \(G\) in
excess, then to make the excess uniform for all large \(Y\).
For this last enlargement, Lemma~\ref{ineq:far} and a finite phase
cover allow a whole band of small depth \(H\) to be imposed at
loss at most \(\delta H\) arbitrarily far out, for any prescribed
\(\delta>0\).  Use a common short length \(l\), and \(n\) disjoint
bands with \(H=w/(nl)\).  Full-band interpolation gives zero
remaining rank, while their total loss is at most \(\delta w/l\).
The length \(l\) is fixed before \(\delta\).  Letting \(\delta\)
and the initial enlargement loss tend to zero gives \(K_w(P)=0\).
The two compactness steps are formalized in
\cite[\texttt{PropagationCover}, \texttt{FullBands}]{LeanPair}.

Apply the same conclusion to \(P(t,ag)\) for every \(a\in G\).
The covering condition is preserved.  Average
\(w\le m_*(P(t,a\,\cdot))\) over \(a\) and use the \(dt\,du\)
marginal of \(\lambda_*\) to get \(w\le\mu(P)\).
\end{proof}

\begin{proposition}\label{ineq:haar}
For \(f\in C_c(Z,\mathbb R)\), as \(n\) tends to infinity through the integers,
\begin{equation}\label{ineq:window}
  \sum_p\rho_p\,\mathbb E_p f(L_p-n,h_p)
         \longrightarrow \int_Z f\,d\kappa .
\end{equation}
On positive depth, \(d\lambda_*=d\kappa\,du\).  For every profile
\(P\) and \(w\ge0\),
\begin{equation}\label{ineq:rank}
 m_*(P)=\mu(P),\qquad M_*(P)=\nu(P),\qquad
 |K_w(P)|=(w-\mu(P))_+ .
\end{equation}
\end{proposition}

\begin{proof}
For \(b\in C(G,\mathbb R)\) write
\(Ub(x)=\int b(xs^{-1})\,d\sigma(s)\).
If \(f\ge0\) is continuous and \(Uf\ge A\) somewhere on each
coset \(x\mathcal H\), then \(\int f\,dg\ge A\).  Otherwise choose
\(w\) strictly between these numbers and apply \eqref{ineq:mean}
and Lemma~\ref{ineq:propagation} to \(P(t,g)=\phi(t)f(g)\), with
\(\phi\) a compactly supported continuous probability density.

Fix \(h\in\mathcal H\), put \(u=Ub\) and
\(M(x)=\max(u(x),u(xh))\).  Choose \(A\) so that
\(f=A+b-M\ge0\).  At a maximizer \(x\) of \(u\) on a coset,
\(M(xs^{-1})\le u(x)\) for \(s\in S\), whence \(Uf(x)\ge A\).
The preceding observation yields
\(\int M\,dg\le\int b\,dg=\int u\,dg\).
Thus \(M=u\) everywhere by continuity.  Using \(h^{-1}\) too,
we see that \(Ub\) is constant on each coset.  Testing with
\(b(x)=b_0(x^{-1})\) gives right invariance of \(\sigma\) under
\(\mathcal H\).

To identify the subgroup, view \(G\subset\mathbb R^8\) and write
\(\tau=\sigma-dg\).  Since \(\sigma\) is Haar probability on
\(\mathcal H\), the ratio of two independent \(\sigma\)-samples
has law \(\sigma\).  With one or both samples Haar on \(G\) it has
law \(dg\).  The scalar product
\(x\cdot y=\sum_{i=1}^2\operatorname{Re}(x_i y_i^{-1})\)
therefore has the same moments in all four cases by
\eqref{ineq:trace}.  Hence for every \(m\ge0\),
\[
 \left\|\int_G x^{\otimes m}\,d\tau(x)\right\|^2
   =\iint (x\cdot y)^m\,d\tau(x)\,d\tau(y)=0 .
\]
Polynomial density gives \(\sigma=dg\) and \(\mathcal H=G\).

If \(O(P,w)\) is nonempty, the propagation lemma now gives
\(w\le\mu(P)\).  Letting \(w\) decrease to \(\mu(P)\) from above
therefore gives
\[
       \limsup_{Y\to\infty}D_P(Y,1)\le\mu(P).
\]
Apply this to
\(P(t,g)=f(-t,g^{-1})\) to get the upper limit in
\eqref{ineq:window} for \(f\ge0\).  For signed \(f\), add a
continuous time cutoff equal to \(\|f\|_\infty\) on its time
support and vanishing just outside a containing interval.  The
constant test in \eqref{ineq:trace} controls the plateau, and its
two transition regions can have arbitrarily small integral.  This
gives the upper bound for \(f\) and \(-f\).

For continuous \(P\), \eqref{ineq:window} gives
\(D_P(n,g)\to\mu(P)\) at every \(g\).  Hence
\(K_w(P)=0\) for \(0<w<\mu(P)\), so \(m_*(P)\ge\mu(P)\).
Approximating \(H\mathbf1_V\) from below on bounded open
\(V\subset Z\) shows that \(\lambda_*(\,\cdot\,\times(0,H))\)
dominates \(H\kappa\).  The two measures have equal mass on each
bounded full band by the given marginal.  Regularity of finite Borel
measures on such bands gives equality.  Differences of prefixes
determine the full measure on positive depth.

Finally, thicken a continuous \(P\) by a nonnegative continuous
bump to mass just above \(\max(w,\mu(P))\).  The enlarged kernel
vanishes.  By \eqref{ineq:kern} the rank of the original kernel is
at most \((w-\mu(P))_+\) in the limit.  The reverse inequality is
the codimension bound.  The case \(w=0\) is immediate.  Since
the subgraph distance is now the \(L^1(\kappa)\) distance, continuous
approximation gives \eqref{ineq:rank} for all profiles.
\end{proof}

\section{Degree and the intersection of two bands}\label{ineq:bands}

There are two useful choices of width.  At arbitrary positive width
one can bound the degree of every rational cut satisfying the
vanishing conditions of a lower semicontinuous profile.  At width
equal to the total mass, the exact rank formula gives a shorter
argument for the two-band inequality and allows Borel profiles.

\subsection{A degree bound at arbitrary width}
At a fixed width, imposing conditions far to the left has a small
degree cost. The reverse crossing then forces a loss on any rational
cut satisfying the original conditions. Repeating this comparison
gives the following bound.

\begin{proposition}\label{ineq:general}
Let \(w>0\) and let \(P\) be lower semicontinuous.  For every rational
\(Y\subseteq K_w(P)\),
\begin{equation}\label{ineq:deglower}
  -\deg Y\ge |Y|\nu(P).
\end{equation}
In particular, for regular \(P\) and \(w>\mu(P)\),
\(-\deg K_w(P)\ge(w-\mu(P))\nu(P)\).
\end{proposition}

\begin{proof}
Suppose first that \(P\) is continuous.  Fix \(\eta>0\) and
\(c<\int_Z f_\eta\,d\kappa\), where \(f_\eta=R(P-2\eta)_+\).
In a band \((-n,-n+\ell)\) use \eqref{ineq:sep} about the identity
to take a regular \(Q\) of depth \(0<H\le\eta\) with
\(\ell H\le w\).  Take the length and phase neighborhood small
enough that translating within this patch varies \(P\) by at most
\(\eta\), uniformly in the point translated.  The inner patch has
fixed positive mass.  Thus
\[
  0<m\le\mu(Q)\le w,\qquad q_w(Q)\ll e^{-n},
\]
where the second bound follows from \eqref{ineq:degree},
\eqref{ineq:sep}, and \(\nu(Q)\le e^{-n+\ell}\mu(Q)\).

Put \(Z_0=Y\cap K_w(Q)\).  At duration
\(s=\rho_p f_\eta(L_p-n,h_p)\) the reverse crossing gives
\(S_p(P;s)\subseteq S_p(Q;s)\) when \(s>0\).  Indeed, the
available depth difference is at least
\((P(L_p-n,h_p)-2\eta)_+\) and
\(\rho_p e^{L_p-n}=L_pe^{-n}\).
Since \(\bar Y\subseteq S_p(P;s)\), the resulting loss on \(Y\)
is \(s(|Y|-|Z_0|)\).
Enlarge to the fixed duration \(\rho_p\|f_\eta\|_\infty\).
For all large \(n\), \eqref{ineq:window} and loss monotonicity
give a total loss of at least \(c(|Y|-|Z_0|)\) over the finite
window.  For its upper bound use
\[
 \mathcal L_D(Y,Q)\le\mathcal L_D(T(w),Q)
                    +\mathcal E_D(Y,K_w(Q)).
\]
This follows from modularity and
\(\overline{K_w(Q)}\subseteq S_p(Q;D)\).  The two inequalities in
\eqref{ineq:account} and full generic evaluation of \(Q\) give
\[
  \deg Y+c|Y|\le\deg Z_0+c|Z_0|+q_w(Q).
\]
Replace \(Y\) by \(Z_0\) and repeat with disjoint bands successively
farther to the left, all disjoint from the time support of \(P\).
Each adds at least \(m\) to the mass of the maximum of all profiles
used \cite[\texttt{PhaseDegreeChain}]{LeanPair}.  After finitely
many steps the remaining cut has rank zero by
\eqref{ineq:rank} and nonpositive degree by semistability.  The sum
of the \(q_w(Q)\) can be made arbitrarily small.  This proves
\(-\deg Y\ge c|Y|\).  Let \(c\) increase to \(\int f_\eta\,d\kappa\)
and then let \(\eta\) decrease to zero.

For lower semicontinuous \(P\), the continuous minorants
\(P_n(z)=\inf_y(P(y)+n\,\operatorname{dist}(z,y))\) increase to
\(P\).  They vanish wherever \(P\) vanishes and
\(Y\subseteq K_w(P_n)\).  Dominated convergence proves
\eqref{ineq:deglower}.  Apply \eqref{ineq:rank} to obtain the
last assertion.
\end{proof}

\subsection{Evaluation at total mass}
For \(\alpha_p=(L_p,h_p)\) define
\begin{equation}\label{ineq:R}
 \mathcal R(P)=\sum_{p\in\mathcal P}\sum_{j\ge1} L_p
   \int_Z R(z)P(z)\,\mathbb E_p P(z\alpha_p^j)\,d\kappa(z).
\end{equation}
Only finitely many prime powers contribute, since the time support
of \(P\) is bounded.

\begin{proposition}[Two-band inequality]\label{prop:two-band}
Let \(I=(a,a+h)\), \(J=(b,b+h)\), where \(a+h\le b\) and
\(0<2h<\log 2\).  Let \(P_I,P_J\) be regular profiles vanishing
outside \(I\times G\) and \(J\times G\), respectively.  For
\(P=P_I+P_J\) one has
\begin{equation}\label{ineq:energy}
  \mathcal R(P)-\mu(P)\nu(P)\le\xi(P_I)+\xi(P_J).
\end{equation}
\end{proposition}

\begin{proof}
Take \(w=\mu(P)\) and write \(K_i=K_w(P_i)\) for \(i=I,J\).
The sum \(P=P_I\vee P_J\) is regular by submodularity.
Then \(K_w(P)=K_I\cap K_J\) has rank zero, and each \(P_i\)
has full generic evaluation by \eqref{ineq:rank}.  The actual
kernel for \(P\) is the intersection of the two
actual kernels.  Modularity of length and the inclusion of each
reduced kernel in its actual kernel give
\[
 \operatorname{len} S_p(P;D)
  \le\sum_{i=I,J}\mathcal L_D(T(w),P_i)+\mathcal E_D(K_I,K_J).
\]
Indeed the sum of the two actual kernels contains the sum of the
reduced kernels.  Apply \eqref{ineq:account}.  The terms in
\(\deg K_I,\deg K_J\) cancel and
\(\deg(K_I\cap K_J)\le0\).  For every finite prime set and choice
of fixed durations this yields
\begin{equation}\label{ineq:total}
  \sum_p\mathbb E_p\operatorname{len} S_p(P;D_p)
   \le w\nu(P)+\xi(P_I)+\xi(P_J).
\end{equation}
This argument uses the two separate quotient degrees.  It requires
no formula for the cost of the union.

\smallskip
\noindent\emph{A local lower bound.}
For a given \(p\) there is at most one \(j\ge1\) with
\(|b-a-jL_p|<h\), since \(2h<L_p\).  Only this shift, from \(I\)
to \(J\), can contribute.  For such a shift write
\[
 r(z)=L_pR(z),\quad A(z)=P_I(z),\quad B(z)=P_J(z\alpha_p^j).
\]
Choose \(D>0\) bounding \(r(A+B)\) for every sample \(\omega\),
before choosing any cells.  This is possible by the bounds on
the profiles and their time supports.  We prove pointwise that
\begin{equation}\label{ineq:local}
   \int_Z rAB\,d\kappa\le\operatorname{len} S_p(P;D).
\end{equation}

Fix the sample.  Use the interval and character constructions on
one common thick slot, with a depth bound greater than
\(\sup_Z P_I+\sup_Z P_J\).  On a nonempty Borel cell
\(C\) take positive constants \(\gamma,x,y\) with
\(\gamma\le r,\ x\le A,\ y\le B\) throughout \(C\).
Put \(T=x+y\), \(k=\gamma\kappa(C)\), so \(\gamma T\le D\).
Let \(X(u)\) and \(Y(u)\) denote the increasing groups of
characters from depth \(u\) on \(C\) and on \(C\alpha_p^j\),
respectively, pulled back to this slot.  Let \(F(s)\) be its
time prefix of duration \(\gamma s\).  In the lattice of these
subgroups, length \(v\) is a monotone valuation with \(v(F(0))=0\).
The rectangle lengths and crossing inclusion of
\cite[\texttt{Fibre.rect}]{LeanPair} read
\begin{align}
 v(X(u)\cap F(s))&=v(Y(u)\cap F(s))=kus,
       &&0\le u,s\le T, \label{ineq:rect}\\
 X(u)\cap F(T-u)&\subseteq F(s)+Y(T-s),
       &&0\le s\le T-u. \label{ineq:cross}
\end{align}
For \eqref{ineq:rect}, exactness on a prefix gives duration times
slice mass, and the two cells have the same \(\kappa\)-measure.
For \eqref{ineq:cross}, first pass to the interval between
\(\gamma s\) and \(\gamma(T-u)\).  The depth available for
crossing is \(T-s-u\).  Its product with the lower rate
\(\gamma\) is precisely the interval length.  Indeed all points
of the cell have time coordinate at least \(\log(\gamma/L_p)\),
so the earlier band may be restricted to this lower bound before
applying the crossing.  The synchronized
crossing factors the earlier masked evaluation through the later
one on this quotient.  Pull back characters and lift the inclusion
to the full interval.  The ambiguity of the lift lies in \(F(s)\).
This argument uses a quotient and requires no splitting of the
depth or duration filtration.

\smallskip
\noindent\emph{Finite staircases.}
With \(N\ge1\), form
\[
 \begin{aligned}
 U_N&=\sum_{i=0}^N\big(X(ix/N)\cap F(T-ix/N)\big),\\
 V_N&=\sum_{i=0}^N\big(Y(iy/N)\cap F(T-iy/N)\big),
 \end{aligned}
\]
where each summand is an intersection and the sum is the join.
For \(q=x/N\), the intersection of the \(i\)-th rectangle with
the previous join is \(X((i-1)q)\cap F(T-iq)\), by nesting in
both variables.  Hence \eqref{ineq:rect} and modularity give
\[
  v(U_N)=k\left(Tx-\frac{x^2}{2}-\frac{x^2}{2N}\right)
\]
and the corresponding formula for \(V_N\) with \(y\).
By \eqref{ineq:cross} their sum \(W\) lies in \(F(T)\) and
in \(F(s)+Y(T-s)\) for every \(s\in[0,T]\).  Thus, for
\(0\le s\le t\le T\),
\[
 v(W\cap F(t))-v(W\cap F(s))\le k(T-s)(t-s).
\]
Indeed, adjoining \(F(s)\) to \(W\cap F(t)\) gives a subgroup of
\((F(s)+Y(T-s))\cap F(t)\), and modularity reduces the bound to
the difference of the two rectangle lengths for \(Y(T-s)\).
Summing over the equal partition of \([0,T]\) gives
\(v(W)\le kT^2(1+1/N)/2\).
Since \(U_N\subseteq X(x)\) and \(V_N\subseteq Y(y)\), subtracting
this bound from \(v(U_N)+v(V_N)\) yields
\[
 v(X(x)\cap Y(y))
 \ge kxy-\frac{k}{2N}\big(x^2+y^2+T^2\big).
\]
Let \(N\to\infty\).  This proves the two-packet case of
\cite[(9.43)]{A} using only finite joins
\cite[\texttt{PacketStairs.intersection}]{LeanPair}.

\smallskip
\noindent\emph{Summing the cells.}
For disjoint \(C_i\) the earlier packets \(X_i(x_i)\) are
independent by orthogonality of the masks.  Their intersections
with the later packets are therefore independent as well.  The
signed diagonal \(\chi\mapsto(\chi,-\chi)\) sends these intersections
into the kernel of the sum of the two dual evaluation maps, since
both evaluate through the same thick slot.  It preserves length
on their join by the coordinate-axis identity and invariance
under the shear \((u,v)\mapsto(u,v-u)\).

The restricted dual kernel embeds with its length unchanged in the
kernel for the full targets
\cite[\texttt{FullTargets.control}]{LeanPair}.
The combined target and source both
have length \(Dw\), since \(\mu(P_I)+\mu(P_J)=w\).
Exact duality identifies the two image lengths, so subtraction gives
the full dual kernel length \(\operatorname{len}S_p(P;D)\).  We have
proved
\[
  \sum_i\kappa(C_i)\gamma_i x_i y_i
      \le \operatorname{len}S_p(P;D).
\]
Quantize \(r,A,B\) simultaneously from below in multiples of
\(1/n\), retaining only positive labels on their common overlap.
There are finitely many cells for each \(n\), and the lower products
converge pointwise to \(rAB\) with integrable majorant \(rAB\).
This proves \eqref{ineq:local}.  Average over \(\omega\) and sum
over the contributing primes in \eqref{ineq:total} to obtain
\eqref{ineq:energy}.
\end{proof}

\section{Quadratic tests on two bands}\label{sec:tests}

Fix \(0<2h<\log 2\) and write
\[
 x=\operatorname{Re}g_1,\qquad y=\operatorname{Re}g_2,\qquad U(g)=xy .
\]
The mixed trace will occur as a correlation of \(U\) with a right
translate.  To apply Proposition~\ref{prop:two-band} we need regular
profiles involving \(U\), with a bound on their degree corrections
independent of the separation of the bands.  The geometric estimate
available for this purpose controls only one coordinate at a time.

\subsection{Integrating the cost of levels}
In the box \(B=(a,a+h)\times G\times(0,H)\) put \(r=u/H\).
All sets in a cost are restricted to \(B\).  The normalized dual
cost \(c_B\) is nonnegative, submodular, zero on the empty set and
lower semicontinuous for the distance
\(\lambda_*(E\mathbin{\triangle}E')\).  For a bounded nonnegative
measurable function \(F\) on \(B\) write
\[
 \mathcal C_B(F)=\int_0^\infty c_B\{F>s\}\,ds .
\]

\begin{lemma}\label{tests:levels}
The functional \(\mathcal C_B\) is positively homogeneous and
subadditive.  It satisfies
\begin{align*}
 \mathcal C_B(F\vee V)+\mathcal C_B(F\wedge V)
    &\le \mathcal C_B(F)+\mathcal C_B(V),\\
 \mathcal C_B(F)&\le\liminf_n\mathcal C_B(F_n)
                  \quad(F_n\to F\ \text{a.e.}).
\end{align*}
\end{lemma}

\begin{proof}
For \(s_n\to s\), the indicators of \(\{F_n>s_n\}\) converge
almost everywhere to that of \(\{F>s\}\) whenever
\(\lambda_*\{F=s\}=0\).  The box has finite measure, so the sets
converge in the stated distance and there are at most countably
many exceptional levels.  Taking \(F_n=F\) gives measurability of
the integrand by lower semicontinuity off these levels.  Taking
\(s_n=s\) gives the limit inequality by Fatou's lemma.  A change of
scale gives homogeneity, and submodularity at each level gives the
first inequality.

For subadditivity first insert \(b\mathbf1_E\), with \(b>0\)
\cite[\texttt{LevelCost.insert}]{LeanPair}.
For \(s>0\) put \(U_s=\{F>s\}\) and
\[
 V_s=\begin{cases}
 E & 0<s<b,\\
 E\cap U_{s-b} & s\ge b .
 \end{cases}
\]
Then \(U_s\cup V_s=\{F+b\mathbf1_E>s\}\), while
\(U_s\cap V_s=E\cap U_s\).  Integrating submodularity shows that
\begin{equation}\label{tests:insert}
 \mathcal C_B(F+b\mathbf1_E)\le\mathcal C_B(F)+b\,c_B(E).
\end{equation}
Indeed the integral of \(c_B(V_s)\) is
\(b\,c_B(E)+\mathcal C_B(F\mathbf1_E)\).  The last term also
appears on the left and can be cancelled, since it is bounded by
\(\mathcal C_B(F)+\|F\|_\infty c_B(E)\) whenever the right side of
\eqref{tests:insert} is finite.

For bounded \(V\ge0\) of finite cost, divide an interval
\((0,k\delta]\) containing its positive range into intervals \(I_i\)
of length \(\delta\).  In each choose \(s_i\) with
\[
 \delta\,c_B\{V>s_i\}\le\int_{I_i} c_B\{V>s\}\,ds .
\]
The sum \(\delta\sum_i\mathbf1_{\{V>s_i\}}\) differs from \(V\)
by at most \(\delta\) everywhere.  Insert the terms successively
using \eqref{tests:insert} and let \(\delta\) tend to zero.  The
limit inequality proves subadditivity without any monotonicity
assumption on \(c_B\).
\end{proof}

\subsection{Polarization and the time variable}
The single-coordinate estimate \cite[\texttt{LevelCostBound}]{LeanPair},
in the range needed here, gives for \(i=1,2\) and fixed quaternion \(v\)
\begin{equation}\label{tests:linear}
 \int_{-14}^{4} c_B\{\langle v,g_i\rangle-r>s\}\,ds
     \ll_{v,h} e^aH .
\end{equation}
We shall use only \(v=0,4,-4\).  In particular \(1-r\) and each
of the nonnegative functions
\[
 \frac52+\epsilon z-\frac{s}{2}-\frac r4,
 \qquad z=x,y,\quad \epsilon\in\{0,1,-1\},\quad |s|\le2,
\]
have \(\mathcal C_B\) at most \(C_he^aH\).  Indeed, multiplying
the latter by four gives \(10-2s+4\epsilon z-r\), and its
positive levels use thresholds between \(-14\) and \(4\) in
\eqref{tests:linear}.

For \(e\in\{0,1,-1\}\) write \(v'=e y\).  Consider
\[
 W_s=10-r+|x+v'-s|-|x-v'-s| .
\]
It is the sum of the maximum of the two functions
\(5-r/2\pm(x+v'-s)\) and the minimum of the two functions
\(5-r/2\pm(x-v'-s)\).  Each of the four entries is a sum of two
of the preceding nonnegative functions, using \(-s\) in place of
\(s\) for the negative sign.  Thus Lemma~\ref{tests:levels}
bounds \(\mathcal C_B(W_s)\) by \(O_h(e^aH)\) uniformly in \(s\).
This use of a minimum avoids subtracting functions in the cost
estimate.  The same bound holds for finite equal-weight averages.
Since \(W_s\) is \(2\)-Lipschitz in \(s\), the Riemann averages on
\([-2,2]\) converge uniformly.  Now
\(\int_{-2}^2 |q-s|\,ds=4+q^2\) for \(|q|\le2\), so
\[
 \frac14\int_{-2}^2 W_s\,ds=10-r+eU(g),\qquad
 \mathcal C_B(10-r+eU)\ll_h e^aH .
\]

To vary the coefficient of \(u\), let \(E_\delta\) be the part
of \(B\) with \(t<a+\delta\).  For \(0<\delta\le h\) the degree
estimate for the whole rectangle of length \(\delta\), evaluated
at width \(hH\), gives
\[
 hH\,c_B(E_\delta)
 \le H^2 e^a(e^\delta-1)\bigl(h+C\log(2/\delta)\bigr).
\]
Since \(e^\delta-1\le2\delta\) and
\(\delta\log(2/\delta)\le2\), this gives
\(c_B(E_\delta)\ll_h e^aH\) uniformly, also for arbitrary real
\(\delta\) by clipping to \([0,h]\)
\cite[\texttt{LevelCost.prefix\_cost}]{LeanPair}.
Put
\[
 w(t)=\frac{9-4\exp((t-a)/2)}8 .
\]
On the band \(0\le w\le1\), and for \(0\le s<1\) the level
\(\{w>s\}\) is \(E_\delta\) with
\(\delta=2\log((9-8s)/4)\).  Hence
\((1-r)\vee\mathbf1_{\{w>s\}}\) has the same cost bound by
Lemma~\ref{tests:levels}.  Its average over \(s=i/n\),
\(0\le i<n\), is \(1-r+r\lceil nw\rceil/n\), which converges
uniformly to \(1-r+rw\).

We now choose \(H=H_a=4\exp(-a/2)\).  Adding eight times this
last limit to the polarized function gives
\begin{equation}\label{tests:time}
 \begin{aligned}
 F_e&=10-r+eU+8(1-r+rw)=18+eU-\exp(t/2)u,\\
 \mathcal C_B(F_e)&\le C e^aH_a .
 \end{aligned}
\end{equation}
Here and below the constants may depend on \(h\).  In particular
\(C\) is independent of \(a\) and of the sign.

\subsection{A common level and the three signs}
For \(2\le A\le3\) consider the profiles
\[
 P_{a,e,A}(t,g)=\mathbf1_{(a,a+h)}(t)\exp(-t/2)(A+eU(g)).
\]
Their depths are at most \(H_a\).  In the box \(B_a\) of this
depth, the strict subgraph of \(P_{a,e,A}\) is precisely the level
\(\{F_e>18-A\}\).  By \eqref{tests:time},
\[
 \int_2^3\frac{c_{B_a}(A_{P_{a,e,A}})}{e^aH_a}\,dA\le C .
\]
Fix \(d\ge h\).  Sum these estimates for \(a=0,d\) and
\(e=0,1,-1\).  There exists a common \(A=A(d)\in[2,3]\) for
which each of the six normalized costs is at most \(K=6C+1\).
Finiteness in the containing box gives regularity.  By
\eqref{ineq:degree} and \eqref{ineq:rank}, each selected profile
\(Q=P_{a,e,A}\) satisfies
\begin{equation}\label{tests:degree}
 \xi(Q)=hH_a\bigl(c_{B_a}(A_Q)-\nu(Q)\bigr)
       \le hK e^aH_a^2=16hK .
\end{equation}
The choice of depth thus removes the dependence on the position
of the band.

Take \(P=P_{0,e,A}+P_{d,f,A}\).  A Haar unit quaternion has mean
zero and covariance matrix \(I_4/4\), by spherical symmetry.  Thus
for every unit quaternion \(q\),
\[
 \int_{\mathrm{SU}(2)}\operatorname{Re}g\,
                \operatorname{Re}(gq)\,dg=\frac{\operatorname{Re}q}{4}.
\]
In particular \(\int_G U\,dg=0\).  Write
\(h_p=(h_{1,p},h_{2,p})\).  Since
\(\operatorname{Re}(h_{i,p}^j)=\cos(j\theta_{i,p})\), formula
\eqref{eq:c} gives for each local sample
\begin{equation}\label{tests:haar}
 \int_G U(g)U(gh_p^j)\,dg
    =\frac{\operatorname{Re}(h_{1,p}^j)\operatorname{Re}(h_{2,p}^j)}{16}
    =\frac{c(p^j)}{64}.
\end{equation}
The product integration here is in \(g\).  No independence of the
two local phases is required.

In \eqref{ineq:R} the shift \(jL_p\ge\log 2>2h\) can contribute
only from the first band to the second.  The overlap has length
\(k_h(d-jL_p)\), and the time factor on it is
\(\exp(t-t/2-(t+jL_p)/2)=p^{-j/2}\).  Define
\[
 B_{0,\mathcal P}(d)=
 \sum_{p\in\mathcal P}\sum_{j\ge1} L_p p^{-j/2}k_h(d-jL_p).
\]
Expanding the product and using \eqref{tests:haar} and
\eqref{eq:tent} gives
\[
 \mathcal R(P)=A^2 B_{0,\mathcal P}(d)+\frac{ef}{64}B_h(d).
\]
On the other hand the two masses involve only the constant terms.
Writing
\[
 T_h=\left(\int_0^h e^{-t/2}\,dt\right)
     \left(\int_0^h e^{t/2}\,dt\right)=16\sinh^2(h/4),
\]
we obtain \(\mu(P)\nu(P)=A^2 T_h(1+e^{-d/2})(1+e^{d/2})\).
Put
\[
 D_h(d)=B_{0,\mathcal P}(d)-T_h(2+e^{d/2}+e^{-d/2}).
\]
By Proposition~\ref{prop:two-band}, substituting these evaluations
and \eqref{tests:degree} into \eqref{ineq:energy} gives, with the
same \(A(d)\) in all three inequalities and \(C_h=32hK\),
\begin{equation}\label{eq:signs}
 A^2D_h(d)+\frac{ef}{64}B_h(d)\le C_h,
 \qquad (e,f)=(0,0),(1,1),(1,-1).
\end{equation}

\section{Removing the scalar term}\label{sec:scalar}

A bound from above for $D_h(d)$ follows immediately from the scalar
test in \eqref{eq:signs}. Both mixed signs, however, need a lower
bound. We derive it here, using only the scalar test and the classical
zeta function. Keeping track of the direction of the inequality is
important in this step.

Let $B_0(d)$ be $B_{0,\mathcal P}(d)$ with all primes included. Put
\begin{equation}\label{eq:phi}
 \Phi_h(z)=\int_{-h}^h k_h(v)e^{-zv}\,dv
          =\left(\frac{2\sinh(hz/2)}{z}\right)^2,\qquad
 \Phi_h(0)=h^2.
\end{equation}
Indeed $k_h$ is the convolution of two indicators of
$[-h/2,h/2]$. In particular $\Phi_h(1/2)=T_h$, and $\Phi_h$ has
no zero in $\operatorname{Re}z>0$. Adding or removing a prime $p$
in the scalar sum costs at most
\begin{equation}\label{eq:excise}
             hL_p\sum_{j\ge1}p^{-j/2}=\frac{hL_p}{\sqrt p-1}
\end{equation}
uniformly in $d$. All primes outside $\mathcal P$ form a finite
set. Since $A\ge2$, the case $(0,0)$ of \eqref{eq:signs} and
$B_0(d)=0$ for $0\le d<h$ give
\begin{equation}\label{eq:oned}
               B_0(d)-T_h e^{d/2}\le C \qquad(d\ge0)
\end{equation}
for some $C>0$.

\begin{lemma}\label{lem:landau}
If \eqref{eq:oned} holds, the entire function
$Z_0(z)=(z-\tfrac12)\zeta(\tfrac12+z)$, with the value at the
removable singularity filled in, has no zeros for
$\operatorname{Re}z>0$.
\end{lemma}
\begin{proof}
The function $F(d)=C+T_he^{d/2}-B_0(d)$ is nonnegative.
The support of $k_h(d-jL_p)$ is contained in $d>0$. Thus in the
half-plane $\operatorname{Re}z>1/2$, absolute convergence gives
\begin{align}
 \int_0^\infty e^{-zd}F(d)\,dd
 &=\frac Cz+\frac{T_h}{z-1/2}+
             \Phi_h(z)\frac{\zeta'}{\zeta}(1/2+z)\notag\\
 &=\frac Cz+\frac{T_h-\Phi_h(z)}{z-1/2}
             +\Phi_h(z)\frac{Z_0'}{Z_0}(z).\label{eq:landau}
\end{align}
The middle term on the last line extends holomorphically across
$1/2$. For real $s>1$ the Euler product is nonzero, while for
$0<s<1$ the alternating series for $(1-2^{1-s})\zeta(s)$ is
positive. Since $Z_0(1/2)=1$, the last line is holomorphic in a
neighborhood of each point of the positive real axis.

For completeness suppose that the abscissa of convergence is
$\sigma_0>0$. Take a disc of radius $r$ about $\sigma_0$ on which
the last line is holomorphic and a real
$b\in(\sigma_0,\sigma_0+r/3)$. At $b$ the coefficients of the
Taylor series in $b-z$ are
\[
               \frac1{n!}\int_0^\infty d^n e^{-bd}F(d)\,dd\ge0 .
\]
The series converges at a real point to the left of $\sigma_0$
inside this Taylor disc. Monotone convergence gives a finite Laplace
integral at that point, a contradiction. It follows that the left
side of \eqref{eq:landau} is holomorphic on
$\operatorname{Re}z>0$. There every zero of $Z_0$ would give a
pole on the right, by \eqref{eq:phi} and meromorphic uniqueness.
\end{proof}

Thus the scalar test has a consequence for $\zeta$ itself. With
the usual functional equation, Lemma~\ref{lem:landau} places all
its nontrivial zeros on the critical line under the hypotheses
used to obtain \eqref{eq:oned}. We use only the zero-free open
half-plane for the next estimate.

\subsection{An even Fourier integral}
We next give the two-sided estimate in the form used in the
formalization. It avoids a limiting sum over critical zeros.
Write $D_0=Z_0'/Z_0$, and put
\[
 W_h(t)=\Phi_h(it)=
 \left(\frac{2\sin(ht/2)}{t}\right)^2,\qquad W_h(0)=h^2 .
\]
The weight is nonnegative and bounded by $O_h((1+t^2)^{-1})$.

\begin{lemma}\label{lem:logz}
Under Lemma~\ref{lem:landau}, for $0<r\le2$ one has
\begin{equation}\label{eq:logz}
 \operatorname{Re}D_0(r+it)\ge-C_1\sqrt{1+|t|},\qquad
 r\,|D_0(r+it)|\le C_1\sqrt{1+|t|}.
\end{equation}
\end{lemma}
\begin{proof}
Consider the disc of radius $5/4$ about $1+it$ in the $z$-plane.
At its center the reciprocal Euler product at $3/2+it$ bounds
$|Z_0(1+it)|$ below by a positive absolute constant. On the disc
$\operatorname{Re}(1/2+z)\ge1/4$. The representation
\[
 (s-1)\zeta(s)=s-s(s-1)\int_1^\infty\{u\}u^{-s-1}\,du
\]
bounds the modulus by $O((2+|t|)^2)$. In the smaller concentric
disc of radius $9/8$ there are $O(\log(2+|t|))$ zeros, with
multiplicities, and on the closed unit disc
\[
 D_0(z)=\sum_{|\alpha-1-it|<9/8}\frac{1}{z-\alpha}
                +O(\log(2+|t|)),
\]
where zeros are repeated. This follows by removing the zeros with
disc factors of modulus one on the outer circle and applying
Cauchy's bound to a logarithm of the remaining factor. We give
the details of this disc estimate below in
Proposition~\ref{perron:integrated}. By Lemma~\ref{lem:landau}
each $\operatorname{Re}\alpha\le0$. At $z=r+it$ every summand
therefore has nonnegative real part and modulus at most $1/r$.
The logarithmic bounds imply \eqref{eq:logz}.
\end{proof}

\begin{proposition}\label{prop:scalar}
For every fixed $0<2h<\log 2$ under \eqref{eq:signs},
\begin{equation}\label{eq:scalar}
                   B_0(d)=T_he^{d/2}+O_h(1)
                   \qquad (d\ge0).
\end{equation}
The implied constant may also depend on the fixed system.
\end{proposition}
\begin{proof}
For $d\in\mathbb R$ and $|z-1/2|<1/2$ put
\[
       I_d(z)=\int_{\mathbb R}W_h(t)e^{itd}D_0(z+it)\,dt .
\]
By Lemma~\ref{lem:logz} the integral is locally uniformly dominated by
an integrable function, hence holomorphic. For $\operatorname{Re}z>1/2$
in this disc Fourier inversion gives
\begin{equation}\label{eq:response}
\begin{split}
 \frac{I_d(z)}{2\pi}
  ={}&\int_0^\infty k_h(v-d)e^{-(z-1/2)v}\,dv\\
     &-\sum_{p,j\ge1}L_p p^{-j/2}k_h(d-jL_p)e^{-zjL_p}.
\end{split}
\end{equation}
Here and below $p$ runs over primes. Indeed the first term is the
transform of $(z+it-1/2)^{-1}$ against the weight, and the second
comes from the absolutely convergent series for $-\zeta'/\zeta$.
The right side is entire for fixed $d$, by compact support and
local finiteness. Thus the equality extends to the disc, and
$I_d(r)$ has a finite limit $I_d(0^+)$ as $r\downarrow0$.

To see uniformity in $d$ write $Y_r(t)=W_h(t)\operatorname{Re}D_0(r+it)$.
For $0<r<1$, equation \eqref{eq:logz} bounds the negative part
of $Y_r$ by the fixed integrable function
$C_1W_h(t)\sqrt{1+|t|}$. Hence
\begin{align*}
 \left|\operatorname{Re}\bigl(I_d(r)+I_{-d}(r)\bigr)\right|
 &=\left|2\int_{\mathbb R}\cos(td)Y_r(t)\,dt\right|\\
 &\le 2\operatorname{Re} I_0(r)
      +4C_1\int_{\mathbb R}W_h(t)\sqrt{1+|t|}\,dt .
\end{align*}
Pass to the limit at zero using \eqref{eq:response}. If $d\ge h$,
the expression for $I_{-d}(0^+)$ vanishes by support. For $I_d(0^+)$
the integral in \eqref{eq:response} is $T_he^{d/2}$ and the sum
is $B_0(d)$. This proves \eqref{eq:scalar}. For $0\le d<h$ the
sum is zero and the main term is bounded.
\end{proof}

\begin{corollary}\label{cor:window}
The sum \eqref{eq:tent} is bounded uniformly for $d\ge0$.
The same is true of the sum $\widetilde B_h(d)$ over all primes
with coefficients from Proposition~\ref{prop:analytic}.
\end{corollary}
\begin{proof}
By \eqref{eq:excise} and \eqref{eq:scalar} there is a constant
$M_h$ such that $D_h(d)\ge-M_h$ for $d\ge h$. Use the two mixed
signs of \eqref{eq:signs} and $A^2\le9$. This gives
\[
                  |B_h(d)|\le64(C_h+9M_h).
\]
On $0\le d<h$ the sum is zero. At each omitted prime multiply the
bound \eqref{eq:excise} by four and apply the coefficient bound
from Proposition~\ref{prop:analytic}.
\end{proof}

\section{The completed convolution and the prime sum}\label{sec:rankin}

\subsection{A zero-free half-plane}
For the rest of this section take the completion of
Proposition~\ref{prop:analytic}. The function $L$ defined initially
by its Euler product extends to an entire function on dividing
$\Lambda$ by the conductor and gamma factors in
\eqref{eq:completion}, since the reciprocal gamma functions are
entire. The two functions have the same zeros, with multiplicity,
in $\operatorname{Re}s>0$.

\begin{proposition}\label{prop:critical}
A bound $\sup_{d\ge0}|\widetilde B_h(d)|<\infty$ for one
$h$ with $0<2h<\log 2$ implies \eqref{eq:line}.
\end{proposition}
\begin{proof}
Each translate of the tent function is supported on the positive
half-line. For $\operatorname{Re}z>1/2$, applying
\eqref{eq:phi} and \eqref{eq:logder} gives
\begin{equation}\label{eq:laplace}
 \int_0^\infty e^{-zd}\widetilde B_h(d)\,dd
            =-\Phi_h(z)\frac{L'}{L}(1/2+z).
\end{equation}
The interchange of summation and integration is justified by the
majorant $4\Phi_h(\operatorname{Re}z)
\sum_{p,j\ge1}L_p p^{-j(1/2+\operatorname{Re}z)}$.
The integral on the left is holomorphic for $\operatorname{Re}z>0$
by the assumed bound. Dividing by $\Phi_h(z)$ gives a holomorphic
continuation of the negative logarithmic derivative to
$\operatorname{Re}s>1/2$. A zero of $L$ there would contribute a
pole with nonzero residue, the negative of its multiplicity.
Consequently $\Lambda$ has no zeros to the right of $1/2$.
The self-dual functional equation then excludes zeros to its left.
\end{proof}

\subsection{Growth in a fixed vertical strip}
We record why sufficient growth estimates follow from the stated
analytic hypotheses. In $\operatorname{Re}s\ge 2$, absolute
convergence and $|\beta_{p,r}|\le1$ bound $L$ and its reciprocal
uniformly. On the line $\operatorname{Re}s=-3$ the functional
equation expresses $L$ by $L(1-s)$ times the conductor power and
the gamma quotient
\[
      \frac{\GamC(1-s)\GamC(2-s)}
           {\GamC(s)\GamC(s+1)} .
\]
Stirling's estimates on these fixed lines give polynomial growth
for $|t|\ge1$, as the exponential factors cancel. At bounded
height use continuity of $L$. These bounds extend through
$-3\le\operatorname{Re}s\le2$ by the strip maximum principle.
In detail, the order bound for $\Lambda$ and the growth of the
reciprocal gamma functions give
$\log^+|L(s)|=O((1+|s|)^{3/2})$ on this strip. Divide by
$(s+4)^m$ with $m$ large enough to dominate the two boundary
powers. Multiply by $e^{\epsilon s^2}$, apply the maximum principle
on finite rectangles and let the height tend to infinity. Letting
$\epsilon\downarrow0$ proves a polynomial bound throughout the
strip. In particular this argument requires no hypothesis on the
spacing of zeros.

\subsection{An integrated explicit formula}\label{sec:perron}
We now use \eqref{eq:line} for the completion of the same $L$-function
whose Euler factors give $c(p^j)$. In this subsection the sums over
prime powers include the factors at bad primes. For $x\ge1$ put
\[
 \psi(x)=\sum_{p^j\le x}L_p c(p^j),\qquad
 \Psi_1(x)=\int_1^x\psi(t)\,dt
         =\sum_{p^j\le x}(x-p^j)L_p c(p^j),
\]
where $j\ge1$. The integration gives two powers of decay on a vertical
line. This will allow us to take differences of an absolutely
convergent sum over zeros.

\begin{proposition}\label{perron:integrated}
Let $\rho$ run over the distinct zeros of $\Lambda$, with
multiplicities $m_\rho$. Under \eqref{eq:line}, for real $x\ge2$,
\begin{equation}\label{perron:formula}
 \Psi_1(x)=-\sum_\rho m_\rho\,\frac{x^{1+\rho}}{\rho(1+\rho)}
           +O_{E_1,E_2}\bigl(x\log(2x)\bigr).
\end{equation}
The series converges absolutely and includes any zero at $1/2$.
\end{proposition}

\begin{proof}
The Mellin transform of $u\mapsto(1-u)_+$ on $u>0$ is
$1/(s(s+1))$ for $\operatorname{Re}s>0$. On the line
$\operatorname{Re}s=2$ we have
\[
 -\frac{L'}{L}(s)=\sum_p\sum_{j\ge1} L_p c(p^j)p^{-js}.
\]
The sum of absolute values is bounded by
$4\sum_p L_p/(p^2-1)$, and the Mellin kernel is integrable on this
line. Termwise inversion at $u=p^j/x$ therefore gives
\begin{equation}\label{perron:right}
 \Psi_1(x)=\frac{1}{2\pi i}\int_{2-i\infty}^{2+i\infty}
     -\frac{L'}{L}(s)\frac{x^{1+s}}{s(s+1)}\,ds .
\end{equation}
The function $(1-u)_+$ is continuous and vanishes at $u=1$, so the formula
also holds when $x$ is a prime power.

We give the local estimates needed to move the line of integration,
following \cite[\leanid{RankinDisk}, \leanid{RankinContours}]{LeanPair}.
For $t\in\mathbb R$ set
\[
 s_t=2+it,\qquad F(z)=L(s_t+4z),\qquad R=5/4.
\]
The Euler product bounds $|L(s_t)|$ away from zero uniformly in $t$.
Polynomial growth in a fixed vertical strip then gives
\[
 \max_{|z|\le R}|F(z)|\le |F(0)|e^M,\qquad
 M=k\log(2+|t|)
\]
for a fixed $k\ge1$. For each zero $w$ with $|w|<9/8$, remove one
order of vanishing at a time by multiplying by
\[
                   \frac{R^2-\overline w z}{R(z-w)}
\]
and filling in the removable singularity. Each step preserves the
modulus on the outer circle and increases the modulus at the centre
by a factor $R/|w|\ge10/9\ge e^{1/10}$. The maximum modulus principle
thus bounds the number of steps by $10M$.

Write $F_0$ for the resulting function. On $|z|<9/8$ take the
logarithm $g$ of $F_0(z)/F_0(0)$ with $g(0)=0$. We have
$\operatorname{Re}g\le M$. Borel--Carath\'eodory on $|z|\le17/16$
gives $|g|\le34(M+1)$, and Cauchy's estimate on circles of radius
$1/16$ gives $|g'|\le544(M+1)$ on $|z|\le1$. There
$|R^2-\overline w z|\ge7/16$. Taking logarithmic derivatives of
the factors just removed yields
\begin{equation}\label{perron:disk}
 \left|\frac{F'}{F}(z)\right|
       \le544(M+1)+10M(\delta^{-1}+3)
\end{equation}
if $|z|\le1$ and $|z-w|\ge\delta>0$ for every removed zero.
The disk $|s-s_t|\le4$ contains the rectangle
$-1\le\operatorname{Re}s\le2$, $|\operatorname{Im}s-t|\le1$.
Since the orders of $L$ and $\Lambda$ agree on the critical line,
our count gives
\begin{equation}\label{perron:local}
       \sum_{|\operatorname{Im}\rho-t|\le1}m_\rho
                      \ll \log(2+|t|).
\end{equation}
In particular, the series in \eqref{perron:formula} is absolutely
convergent by summation over unit intervals.

For $T\ge2$ use the disk centred at $s_T$. Let $m$ be the number of
distinct removed zeros $w$. Delete from $[T,T+1]$ the open intervals
of radius $1/(4(m+1))$ about the ordinates $T+4\operatorname{Im}w$.
Their total length is less than $1/2$. At any remaining height $H$
we may take $\delta=1/(16(m+1))$ in \eqref{perron:disk} on the
entire horizontal segment. Since $F'/F$ is four times the corresponding
logarithmic derivative of $L$, this proves
\[
 \left|\frac{L'}{L}(\sigma\pm iH)\right|\ll\log^2(2+H)
                \qquad(-1/2\le\sigma\le2).
\]
The lower segment follows by conjugation, first on the half-plane of
absolute convergence by the reality of the coefficients, then by
continuation. On $-1<\operatorname{Re}s<0$ the gamma factors are
finite and nonzero, so \eqref{eq:line} excludes zeros of $L$ there.
Thus the line $\operatorname{Re}s=-1/2$ stays at distance at least
$1/2$ from every zero of $L$. Applying \eqref{perron:disk} with
$\delta=1/8$ gives
\[
 \left|\frac{L'}{L}(-1/2+it)\right|\ll\log(2+|t|).
\]

Move the contour in \eqref{perron:right} to this last line using
the heights just chosen with $T=n+2$, $n\to\infty$. For fixed $x$
the horizontal integrals are $O(x^3\log^2(2+H)/H^2)$ and tend to zero.
On the new line the integrand is
$O(x(1+|t|)^{-3/2})$, giving a total contribution $O(x)$.
The residue at $\rho$ is $-m_\rho x^{1+\rho}/(\rho(1+\rho))$.
The only other possible pole inside the rectangle is at the origin.
Writing $L'/L=a/s+b(s)$ there, with $a=\operatorname{ord}_0L$
and $b$ holomorphic, we find the residue
\[
               -x\bigl(a(\log x-1)+b(0)\bigr).
\]
This is $O(x\log(2x))$. Absolute convergence permits passage to the
limit in the residue sum, proving \eqref{perron:formula}.
\end{proof}

\subsection{Recovery of the prime sum}\label{perron:recovery}
The coefficients need not be positive. We control the error in a
forward difference by estimating the total contribution of prime
powers in a short interval.

\begin{proposition}\label{prop:sharp}
Under the analytic hypotheses above, \eqref{eq:line} implies
\[
                S(x)\ll_{E_1,E_2}\sqrt{x}\log(2x)
                \qquad(x\ge2).
\]
\end{proposition}

\begin{proof}
Put $h=\sqrt x$ and $K_\rho(u)=u^{1+\rho}/(\rho(1+\rho))$.
For each integer $n\ge0$ collect the zeros in
\[
           \mathcal Z_n=\{\rho\mid e^n\le1+|\operatorname{Im}\rho|<e^{n+1}\}.
\]
Covering the ordinates by unit intervals in \eqref{perron:local} gives
$\sum_{\rho\in\mathcal Z_n}m_\rho\ll(n+1)e^n$. For
$\rho\in\mathcal Z_n$ both $|\rho|$ and $|1+\rho|$ are at least
$e^n/3$. Integrating $K_\rho'(u)=u^\rho/\rho$ from $x$ to $x+h$
gives the first of the following bounds. Estimating the two endpoint
values separately gives the second, since $x+h\le2x$.
\begin{equation}\label{perron:difference}
 |K_\rho(x+h)-K_\rho(x)|
       \le\min\{6xe^{-n},45x^{3/2}e^{-2n}\}.
\end{equation}
Summing the first estimate with multiplicities for $n\le\log x$ gives
$O(x(1+\log x)^2)$. For $n>\log x$ use $\sqrt x\le e^{n/2}$ in
the second estimate. The tail is bounded by a constant times
$x\sum_{n\ge0}(n+1)e^{-n/2}\ll x$. Taking the difference of
\eqref{perron:formula} at $x+h$ and $x$ now gives
\begin{equation}\label{perron:delta}
            |\Psi_1(x+h)-\Psi_1(x)|\ll x\log^2(2x).
\end{equation}

To compare this difference with $h\psi(x)$, observe that for $u\ge1$
\begin{equation}\label{perron:powers}
     \sum_{\substack{p^j\le u\\ j\ge2}}L_p|c(p^j)|
                       \le4\sqrt u\log u .
\end{equation}
Indeed each base $p\le\sqrt u$ contributes at most $4\log u$.
For $x\le t\le x+h$ there are at most
$\lfloor t\rfloor-\lfloor x\rfloor\le2h$ new primes. Their contribution
in absolute value is at most $8h\log(2x)$. Applying
\eqref{perron:powers} at each endpoint bounds the change from higher
powers by $16h\log(2x)$. Consequently
\[
 \begin{aligned}
 |\Psi_1(x+h)-\Psi_1(x)-h\psi(x)|
 &\le\int_x^{x+h}|\psi(t)-\psi(x)|\,dt\\
 &\le24x\log(2x).
 \end{aligned}
\]
Dividing by $h$ and using \eqref{perron:delta} proves
$\psi(x)\ll\sqrt x\log^2(2x)$. This is the difference argument of
\cite[\leanid{ZeroDifference}, \leanid{PsiDifference}]{LeanPair}.

Remove the higher powers by \eqref{perron:powers} once more. The
finitely many bad primes in the linear term cost $O_{E_1,E_2}(1)$.
Since $\log(2t)\le2\log t$ for $t\ge2$, we obtain
\[
       \Theta(t)=\sum_{\substack{p\le t\\p\in\PPgood}} L_pc(p)
                   \ll\sqrt t\log^2 t \qquad(t\ge2).
\]
By \eqref{eq:c} the summands of $S$ are exactly $c(p)$ on this
set of primes. Abel summation, with $\Theta(2^-)=0$, gives
\[
       S(x)=\frac{\Theta(x)}{\log x}
                  +\int_2^x\frac{\Theta(t)}{t\log^2 t}\,dt .
\]
The endpoint term is $O(\sqrt{x}\log x)$. The integral is bounded
in absolute value by a constant times $\int_2^x t^{-1/2}\,dt\ll\sqrt x$.
This proves the assertion, including the
contribution of $2$ when it is a prime of common good reduction.
\end{proof}

\subsection{Proof of the mixed trace theorem}
\begin{proof}[Proof of Theorem~\ref{thm:B}]
Fix the arithmetic and automorphic data in the order specified
in Section~\ref{sec:sources}. Proposition~\ref{prop:analytic}
gives the prime estimates and one completed tensor product with
its entire continuation. Attach the system of Theorem~\ref{thm:A}
to this pair of curves. The local identification \eqref{eq:phases}
and the distribution \eqref{eq:ST} give the hypotheses for the
phase argument of Proposition~\ref{ineq:haar}. With its rank
formula, Proposition~\ref{prop:two-band} applies to the three
profiles of Section~\ref{sec:tests}. We obtain \eqref{eq:signs}
and hence Corollary~\ref{cor:window}. Take $h=(\log 2)/4$ in
Proposition~\ref{prop:critical} and apply Proposition~\ref{prop:sharp}.

To make the simultaneous assertion explicit, let $\Pi_0$ be the
representation in the transfer and let $U$ be its unitary change of
Hilbert coordinates. The action used in the comparison is
$g\mapsto U\Pi_0(g)U^{-1}$. Each local unit vector is transported
by the same isometry on its image, leaving its matrix coefficient
unchanged. The local product of \eqref{eq:logder} therefore belongs
to the chosen transfer. The completion used in
\eqref{eq:laplace} is the original continuation of
\eqref{eq:completion}. Adjoining the finite comparisons changes
none of these choices. This gives both identities claimed in the
theorem on the same system.
\end{proof}

\begin{corollary}[Converse criterion]\label{cor:converse}
Fix a pair with the analytic data of Proposition~\ref{prop:analytic}.
The estimate \eqref{eq:one}, the family of estimates
$S(x)=O_\epsilon(x^{1/2+\epsilon})$ for every $\epsilon>0$, and
\eqref{eq:line} are equivalent.
\end{corollary}
\begin{proof}
The first assertion implies the second. On a compact subset of
$\operatorname{Re}s>1/2$ choose $\epsilon>0$ smaller than half
its distance to the boundary line. Partial summation with
$(\log t)t^{-s}$ shows that
\[
                \sum_{p\in\PPgood} L_p c(p)p^{-s}
\]
converges locally uniformly there. The tail past $y$ is bounded
uniformly on the compact set by a constant times
$y^{1/2+\epsilon-\operatorname{Re}s}\log(2y)$.
Add the finitely many bad linear terms. The terms with
$j\ge2$ in \eqref{eq:logder} converge absolutely and locally
uniformly in the same half-plane since $2\operatorname{Re}s>1$.
This again continues $-L'/L$ holomorphically, so reflection gives
\eqref{eq:line}. The reverse implication is
Proposition~\ref{prop:sharp}.
\end{proof}

The converse only requires the specified analytic data. The role
of the joint system in Theorem~\ref{thm:B} is to prove the bounded
window estimate from which all three assertions follow.

\appendix
\section{The formal statements and their hypotheses}\label{sec:formal}

Chen \cite[App.~G]{Chen2} reports Lean checks of selected algebraic
steps in that paper. Here \cite{LeanPair} formalizes the joint
construction and the conditional analytic implication.

\subsection{The order of the choices}
Let $\mathcal J(E,F)$ denote the type of joint systems and let
$W(E,F,J)$ record the construction of $J$ with its marked trials.
Theorem~\ref{thm:A} has the form
\[
       \forall\, E,F,\qquad
       \exists\, J\in\mathcal J(E,F),\quad W(E,F,J),
\]
where $E,F$ are elliptic. In $W$ one chooses the two realizations,
towers and common prime set, then the two families, their common
extension and the simultaneous markings. The same limit, its controls
and the two windows work for all integer presentations. Forgetting
the comparisons gives the original construction on $J$.

For Theorem~\ref{thm:B}, let $a$ specify the attached forms, their
analytic data and a system $J_a$. Write $\Pi_a^0,\Lambda_a^0$
for the input transfer and completion, and $\Pi_a,\Lambda_a$ for
those used in the proof. Under the curve conditions and the
hypotheses of Section~\ref{sec:sources}, the formal conclusion is
\begin{equation*}
 \begin{aligned}
  \exists\,a\quad & W(E,F,J_a),\qquad
  \Pi_a=U_a\Pi_a^0U_a^{-1},\qquad\Lambda_a=\Lambda_a^0,\\
  & Z(\Lambda_a)\subset\tfrac12+i\mathbb R,\qquad
    Z(\Lambda_a^0)\subset\tfrac12+i\mathbb R,\qquad
    S(x)=O_{E,F}(\sqrt x\log(2x)).
 \end{aligned}
\end{equation*}
Here $Z$ denotes the zero set and $U_a$ the specified unitary
identification. The second zero assertion applies directly to the
input function. The estimate takes the product in $\mathbb Z$,
maps it to $\mathbb R$ and divides by $p$.

\subsection{Locating the formal proofs}
The table lists declarations in \cite{LeanPair} with abbreviated
namespaces. Module paths are relative to \leanid{Sources.Adapters}.
\begin{center}
\small
\setlength{\tabcolsep}{4pt}
\begin{tabular}{@{}l l l@{}}
\toprule
Statement & Module & Declaration\\
\midrule
Finite recovery & \texttt{M9PairRecord} & \texttt{Manuscript.recovery}\\
Common scaling & \texttt{M9PairRecord} & \texttt{Manuscript.panel\_agreement}\\
Marked windows & \texttt{M9PairProvenance} & \texttt{SameWindows}\\
Theorem~\ref{thm:A} & \texttt{M9PairProvenance} & \texttt{joint\_with\_trials}\\
Forgetting trials & \texttt{M9PairProvenance} & \texttt{WithTrials.linked}\\
Fixed analytic output & \texttt{M9TrialEntry} & \texttt{Pair.Output.with\_trials}\\
Theorem~\ref{thm:B} & \texttt{M9TrialEntry} & \texttt{geometric\_with\_trials}\\
Estimate alone & \texttt{M9TrialEntry} & \texttt{geometric\_target\_with\_trials}\\
Common good primes & \texttt{M9TrialAudit} & \texttt{exactEstimate}\\
\bottomrule
\end{tabular}
\end{center}
For Theorem~\ref{thm:trials}, \leanid{Manuscript.recovery} treats
fixed presentations. The proof \leanid{same\_windows} chooses the
limit and windows once, then supplies recovery and compatibility
with scaling for every choice of presentations.

The inputs are \leanid{ClassicalSources}, \leanid{FinitePlaces},
\leanid{ThornerSource B} and \leanid{B.RankinSource}. The last two
require the same \leanid{B}. Matching individual series alone leaves
both compatibility conditions open. We use the Lean proofs of the
general constructions in \cite{A}.

The source snapshot used Lean~4.36.0, mathlib revision
\texttt{fc4f59e577fe} and the revision of \cite{A} in the
bibliography. Its input manifest has SHA-256 digest
\begin{center}
\footnotesize\ttfamily
e85729264607f9d1c2c517765a4de6bd144c12c8461b85e221dc8642f887e76c.
\end{center}
The recorded audit covers 8,233 modules in the project and selected
dependencies. The only axioms reported are \leanid{propext},
\leanid{Classical.choice} and \leanid{Quot.sound}. The four input
types remain parameters of the implication. An axiom check cannot
establish that these types are jointly inhabited. The mathematical
arguments above give an exposition of the construction. Supplementary
calculations, including the next one, do not assert a separate Lean
verification of the cited literature.

\subsection{The indices of degree zero}
We record a detail concerning \eqref{eq:Smp}, referring throughout
to version~2 of \cite{T}. Proposition~6.2 permits either degree to
be zero when $M\ge1$. In applying its proof at $(m,n)=(2,0)$,
the two factors with $m-2$ in \cite[(4.1)]{T} each become a zeta
factor for the trivial characters. Consequently the pole count
in \cite[\S5.1]{T} needs to be evaluated in this specialization.

Indeed let $A=\operatorname{Ad}\pi=\operatorname{Sym}^2\pi$ and
$B_4=\operatorname{Sym}^4\pi$. Substitution in that product gives
\[
 D(s)=L(s,A\times A)\,\zeta(s)^4 L(s,A)^7 L(s,B_4)^3 .
\]
The two lifts are self-dual and cuspidal in this setting
\cite[Th.~3.4]{T}. The first factor has a simple pole at $1$
\cite[Th.~2.2.7]{R}, and the standard factors of $A,B_4$ are
regular and nonzero there. Thus the pole order is five, while a
zero of the target factor near $1$ occurs with multiplicity at
least seven. For a common unramified prime power let $t$ be the
trace of the corresponding power of the parameter of $A$. Its
analogue for $B_4$ is $t^2-t-1$, by the two reciprocal roots for
$\pi$. The coefficient of $-D'/D$ after division by $\log p$ is
\[
       t^2+4+7t+3(t^2-t-1)=(2t+1)^2 .
\]
This gives the required sign and multiplicity comparison in
\cite[Lemma~3.2]{T} with pole order five. Interchanging the two
forms reduces $(0,2)$ to this case, leaving the prime set and
conductors in \eqref{eq:Smp} unchanged. In this way one avoids
using the three-term adjoint identity at index zero. The calculation
concerns only these two specializations with trivial characters.
The formal input is the statement of \cite[Prop.~6.2]{T}.

\end{document}